\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Singular values of Kloosterman matrices on two progressions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\ph}{\varphi}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\LL}{\mathcal L}
\newcommand{\T}{\mathcal T}

\newcommand{\cG}{\mathcal G}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\mP}{\mathrm{MP}}
\newcommand{\U}{\mathcal U}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Af}{\mathbb A}

\newcommand{\LiH}{\cite{Huixi}}

\makeatletter
\renewcommand*\l@section{\vskip2.1pt plus .4pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Singular values of Kloosterman matrices\\[3pt]
on two progressions\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $K$ have entries $q^{-1}S_q(cm/n)$, with $S_q$ the
classical Kloosterman sum, $c$ a unit and zero columns at nonunits.
Restrict the rows and columns to two arithmetic progressions
of lengths $M\ge N$ in either order, with invertible steps.
For cubefree $q$ we bound the sum of the $2k$-th powers of
the singular values by $q^{o(1)}(1+N(M/q)^k)$ for every fixed
positive integer $k$, uniformly in both initial terms.
We extend a trace argument of Huixi Li by treating the two endpoint
phases without prescribing the frequency sums. At prime powers
a comparison of the degrees of zeros and poles excludes
stationary curves.

For a prime or its square the main term is the moment of
two free projections. As the least prime factor tends to
infinity, an additional Bernoulli projection records the
density of units. For sparse progressions of lengths
$q^{1-o(1)}$ we characterize convergence in law for arbitrary
moduli. A prime of exponent one affects the limit through
the degrees of row vertices in plane trees. A second completion gives
deterministic projections of prescribed ranks that are
asymptotically free in every sequence of dimensions.

Simultaneous dilations and finite completion give a level
of distribution $33/65$ for two intervals and an arbitrary
third coefficient of length at most $X^{1/3}$.
For primes in a fixed class, up to $X^{1/2+1/386-\eps}$,
we reduce a Bombieri--Vinogradov estimate to two families
of products of three primes. We also obtain a fourth-order
upper bound with an explicit coefficient for the mean
absolute error as the exponent decreases to $1/2$.
\end{abstract}
\tableofcontents
\clearpage
\section{Singular values at prescribed positions}\label{sec:moments}

Consider two intervals of length about $q^{1/2}$ in $\Z/q\Z$.
Write a Kloosterman sum at the ratio of a row and a column
index, and divide by $q$. The resulting matrix is a contraction.
The usual bound for the individual sums also gives a bound
of order one for its norm at this scale, up to factors $q^{o(1)}$.
There is substantial cancellation even for much longer intervals.
How is it distributed among the singular values? In particular,
does the position of either interval affect the leading moments?

For $q\ge2$ write $e_q(x)=\exp(2\pi i x/q)$ and
$\U_q=(\Z/q\Z)^\times$. For a unit $c$ let
\begin{equation}\label{eq:K}
 S_q(z)=\sum_{x\in\U_q}e_q(x+z/x),\qquad
 K_{q,c}(m,n)=
 \begin{cases}
 q^{-1}S_q(cm/n)&n\in\U_q,\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
Rows and columns are indexed by all residues, with counting
measure. We restrict $K=K_{q,c}$ to $I\times J$, where $I,J$ are
arithmetic progressions modulo $q$ of lengths at most $q$ with
invertible steps. Let $M$ be the larger length and $N\ge1$ the
smaller, in either order. Put
\[
  \alpha=M/q,\qquad\beta=N/q,\qquad
  L_q=1+\log q,\qquad
  \mathcal S_k=\sum_{i=1}^{N}\sigma_i^{2k},
\]
where $\sigma_i$ are the singular values, including zeros.
Keep track of orientation by writing
$\gamma_1=|I|/q$ and $\gamma_2=|J|/q$.
Throughout, $k$ is a fixed positive integer and the estimates
are uniform in the unit, positions and steps.
A factor $q^{o(1)}$ in an upper bound allows $O_{k,\eps}(q^\eps)$
for every $\eps>0$.

\begin{thm}\label{th:uniform}
For cubefree $q$,
\begin{equation}\label{eq:uniform}
      \mathcal S_k\ll_k q^{o(1)}(1+N\alpha^k).
\end{equation}
\end{thm}
The second term is necessary. For each unit column the
sum of squared absolute entries is $\ph(q)/q$, by
orthogonality. Averaging over the two positions gives
a mean of $MN\ph(q)^2/q^3$ for $\mathcal S_1$.
By convexity, some pair satisfies
$\mathcal S_k\ge N\alpha^k(\ph(q)/q)^{2k}$.
This is the moment version of the lower bound in
\cite[p.~2]{Huixi}. The constant term in \eqref{eq:uniform}
can dominate for short intervals.

\subsect{Two projections}
Let $P_k=P_k(\alpha,\beta)$ be the coefficient of $z^k$ in
the series $H$ with zero constant term satisfying
\begin{equation}\label{eq:series}
           H(1+H)=z(\alpha+H)(\beta+H).
\end{equation}
For example, $P_1=\alpha\beta$ and
$P_2=\alpha\beta(\alpha+\beta-\alpha\beta)$.

\begin{thm}\label{th:main}
For a prime $p$ and $q=p$ or $p^2$,
\begin{equation}\label{eq:prime}
     \mathcal S_k=qP_k+
     O_k\big(L_q^{2k}(1+\sqrt q\,\alpha^{k-1}\beta)\big).
\end{equation}
For $q=p^e$, $e\ge2$, we have more generally
\begin{equation}\label{eq:pp}
    q^{-1}\mathcal S_k=P_k+
     O_k\big(L_q^{2k}(p^{-2}+p^{-1}\alpha^{k-1}\beta)\big).
\end{equation}
\end{thm}
In \eqref{eq:prime} the main term is an equivalent whenever
$N\alpha^k\ge q^\xi$ with $\xi>0$ fixed. Indeed,
$P_k\ge\beta\alpha^k$ as recalled in Section~\ref{sec:free},
and $M^2/q\ge N\alpha^k$.

The polynomials $P_k$ are classical. They are the moments of
$XYX$ for free projections of traces $\alpha,\beta$
\cite[Example~3.6.7]{VDN}. For a matrix analogue take independent
unitarily invariant projections of prescribed ranks.
Their product leads to the Jacobi ensemble
\cite[Sections~2--3]{Collins}. Random restrictions of the discrete
Fourier transform give the same limiting law \cite{Farrell}.
Kunisky \cite[Theorems~1.5 and 1.7, Section~1.2 and p.~5]{Kunisky}
gives general sufficient conditions and discusses the question
of deterministic examples. Here both the matrix and the two
restrictions are deterministic. For instance at prime moduli,
taking the progressions to be the first $\lfloor\alpha_0q\rfloor$
and last $\lfloor\beta_0q\rfloor$ residues, with fixed positive
densities, gives these moments after division by $q$.
No assertion about the limit of the largest singular value
follows from such fixed-order estimates.

Section~\ref{sec:extensions} gives a deterministic example
in every dimension in the direction of the third problem
of \cite[p.~7]{Kunisky}, by changing the inversion on
nonunits. It gives families of projections with arbitrary
ranks and a power saving for every fixed alternating
moment. For earlier deterministic examples see the discussion
of \cite{KuniskyPaley} and the two involutions in
\cite[Example~9]{CVVE}. The construction here does not
address the Paley graph questions in \cite{KuniskyPaley}.
For strong convergence with reduced randomness see
\cite{Kline}.

\subsect{Composite moduli}
There is a further effect even when the least prime factor
$P^-(q)$ tends to infinity. Put $\rho=\ph(q)/q$.
The mean of the first moment over the two positions,
divided by $q$, is $\rho^2\alpha\beta$.
To see what replaces $P_k$, work on
$\ell^2(\Gamma)$ with $\Gamma=\Z*\Z$. Write $A(h)$ and
$B(h)$ for the letters in the two factors. Let
$X,Y$ be the convolution projections given in these
respective factors by the Fourier coefficients
\begin{equation}\label{eq:sinc}
 v_\gamma(0)=\gamma,\qquad v_\gamma(h)=
             \frac{\sin(\pi\gamma h)}{\pi h}\quad(h\ne0)
\end{equation}
of intervals of lengths $\gamma=\alpha,\beta$ on the circle.
Convolution acts on the left. Let $D$ be a diagonal matrix
indexed by $\Gamma$ with independent Bernoulli entries of
mean $\rho$. Write $\delta_g$ for the unit mass at $g$ and set
\begin{equation}\label{eq:model}
 F_k(\alpha,\beta;\rho)=
     \rho\,\E\langle\delta_1,(X D Y D X)^k\delta_1\rangle .
\end{equation}
Here $1$ denotes the identity in $\Gamma$.
For $\rho=1$ this gives $P_k$. The first two moments are
\[
 F_1=\rho^2\alpha\beta,\qquad
 F_2=\rho^2\alpha^2\beta^2+
                 \rho^3\alpha\beta(\alpha+\beta-2\alpha\beta).
\]

\begin{thm}\label{th:bernoulli}
For each $k$ there is $\kappa_k>0$ such that, for every $q$,
\begin{equation}\label{eq:bern}
      q^{-1}\mathcal S_k =
       F_k(\alpha,\beta;\rho)
       +O_k\left(q^{-\kappa_k}+\frac{\beta\alpha^k}{P^-(q)}\right).
\end{equation}
For cubefree $q$ the term $q^{-\kappa_k}$ in this bound
can be replaced by $q^{-1+o(1)}+q^{-\eta_k}\beta\alpha^k$
for some $\eta_k>0$. Theorem~\ref{th:content} gives a main
term independent of both positions with the same errors
and no term involving $P^-(q)$.
\end{thm}

In particular suppose $P^-(q)\to\infty$ and
$(\alpha,\beta,\rho)\to(\alpha_0,\beta_0,r)$.
Pad the squared singular values with zeros to $q$
observations. Their probability measure converges weakly to
the expected spectral measure in \eqref{eq:model} at the limiting
parameters, multiplied by $r$ and with mass $1-r$ added at zero.
This follows by continuity of the moments, proved below,
and polynomial approximation on $[0,1]$. Each $r\in[0,1]$
is possible, by taking successive primes starting at a
growing threshold and using divergence of their reciprocal sum.

\begin{cor}\label{cor:mp}
Suppose $P^-(q)\to\infty$, $\rho\to r$, $N=q^{1-o(1)}$,
$M=o(q)$ and $N/M\to\lambda\in[0,1]$. Then
\[
        \frac1N\sum_{i=1}^N\delta_{\sigma_i^2/\alpha}
          \ \Longrightarrow\
        (1-r)\delta_0+r\,(x\mapsto r x)_*\mP_\lambda ,
\]
where $\mP_\lambda$ denotes the Marchenko--Pastur law of
mean one and aspect ratio $\lambda$, with $\mP_0=\delta_1$.
\end{cor}

There are $N$ observations here. For $r=1$ the limiting
moments are the Narayana polynomials. To explain the power
of $r$ in this corollary, we shall encode a trace by a
walk on a tree. At order $k$ the leading walks in the sparse
limit visit exactly $k$ distinct edges. Each edge has a cost
of $r$, in addition to the initial factor in \eqref{eq:model}.

\subsect{Which moduli give the same sparse limit?}
Take $|I|\sim|J|\sim q/\log q$ and let $p$ run through
large primes. For $q=2p$ and $q=4p$ the density of units
is the same. In both cases the limiting mean of
$\sigma_i^2/\alpha$ is $1/4$, yet its limiting second
moment is $3/16$ in the first case and $1/4$ in the second.
Indeed the local matrix at $2$ discards even columns.
At $4$ it also discards even rows. Section~\ref{sec:sparse}
gives the calculation and proves the following criterion.

\begin{thm}\label{th:classification}
Let $q\to\infty$ through arbitrary integers. Suppose
\[
  N=q^{1-o(1)},\qquad M=o(q),\qquad
             |I|/M\to a,\qquad |J|/M\to b .
\]
Thus $\max(a,b)=1$. The measures
$\nu_q=N^{-1}\sum_{i=1}^N\delta_{\sigma_i^2/\alpha}$
converge weakly if and only if the following conditions hold.
\begin{enumerate}
\item $\rho=\ph(q)/q$ tends to some $r$.
\item If $rb>0$, then for each fixed prime $p$ the
indicator of $p\parallel q$ is eventually constant.
\end{enumerate}
The limit is $\delta_0$ for $r=0$ and
$(1-r)\delta_0+r\delta_r$ for $b=0$.
For $rb>0$ let $E$ consist of the primes with eventual
indicator one. Put
\[
  \nu=\prod_{p\in E}(1-1/p),\qquad
  G_d=\prod_{p\in E}
     \left[\left(1-\frac1{p(p-1)}\right)^d+
                               \frac{p^{-d}}{p-1}\right]\quad(d\ge1).
\]
The limit is supported on $[0,4r]$ with mass
$1-r/\max(a,b\nu)$ at zero. Its moments of order $k\ge1$
are $r^{k+1}[z^k]H$, where the series $H$ has zero
constant term and satisfies
\begin{equation}\label{eq:trees}
             H=\sum_{d\ge1} b^{d-1}G_d\big(z(1+aH)\big)^d .
\end{equation}
\end{thm}

For instance $G_1=1$, and the second moment is
$r^3(a+bG_2)$. When $E$ is empty the limit in
Corollary~\ref{cor:mp} holds with $\lambda=\min(a,b)$,
even along powers of a fixed prime of increasing exponent.
The mass at zero in the limit may include contributions
from positive singular values tending to zero after scaling.

\section{Norms and arithmetic progressions}\label{sec:arithmetic}

\subsect{Simultaneous dilations}
For the arithmetic applications the two intervals in the
matrix arise from small integers. In this case every
simultaneous dilate by a small integer lies in the same
enlarged rectangle. Write $\norm{\cdot}$ for the operator
norm on Euclidean spaces.

\begin{thm}\label{th:norm}
Suppose $q$ is cubefree. Take any two sets contained in
the reductions of $[-M_1,M_1]$ and $[-M_2,M_2]$, each
multiplied by a unit of its own. Write $M=\max(M_1,M_2)$,
$N=\min(M_1,M_2)\ge1$. Then
\begin{equation}\label{eq:norm}
   \norm{K_{I,J}}\ll_k q^{o(1)}
       \min\left(1,\sqrt{MN/q},
           \left(\frac{M^kN}{q^k}\right)^{1/(2k(k+1))}\right).
\end{equation}
\end{thm}
The use of $M,N$ for half-lengths in this statement
only affects constants. Taking $M=N=q^{1/2}$ and $k=2$
gives $q^{-1/24+o(1)}$. At $M=N=q^{2/3}$, $k=4$
gives $q^{-1/60+o(1)}$.
Huixi Li \cite[Theorem~1.1 and remarks on p.~2]{Huixi}
proves a power saving for every modulus and arbitrary
positions when both lengths are at most $q^{1-\eta}$
with fixed $\eta>0$. His saving at the square root
in the setting of Theorem~\ref{th:norm} is $1/32$.
For earlier bounds see \cite{Quotients,Cycles}.
Pascadi \cite[Section~4.2, (4.9)]{PascadiM} studies a
different matrix of Kloosterman sums, with a product in
the parameter on the units. Inverting one index does
not in general preserve the intervals.
Our estimates use the Fourier and stationary phase
arguments of \LiH, a recent preprint. The restrictions on
the positions in \eqref{eq:norm} matter in our proof.

\subsect{Two intervals and a third coefficient}
Let $A,B,Y\ge1$, $X=ABY$, and let $\mathcal I,\mathcal J$
be intervals of at most $A,B$ integers respectively.
Fix $\mathcal Y\subset[1,Y]\cap\Z$. For $u\in\mathcal Y$ put
\[
\begin{aligned}
 E_u(q,a)&=\max_{\mathcal D}
   \abs{\sum_{(m,n)\in\mathcal D}\left(
             \ind_{umn\equiv a\bmod q}
                      -\frac{\ind_{(umn,q)=1}}{\ph(q)}\right)},
 \\
 E(q)&=\max_{a\in\U_q}
                  \left(Y\sum_{u\in\mathcal Y}E_u(q,a)^2\right)^{1/2}.
\end{aligned}
\]
The domains are subrectangles of
$\mathcal I\times\mathcal J$, optionally cut by
$n\le f(m)$ with $f$ monotone in either direction.
The domain can be chosen separately for each $u$.
The initial intervals and $\mathcal Y$ can depend on $q$.

\begin{thm}\label{th:products}
For $0\le y<1/2$ and $k\ge1$ put
\begin{equation}\label{eq:omega}
 \Omega_k(y)=\frac{k(k+2)-(k+1)y}{k(2k+3)}
       =\frac12+\frac{k-2(k+1)y}{2k(2k+3)} .
\end{equation}
Suppose $\Omega_k(y)>1/2$, $\omega<\Omega_k(y)$ and
$Y\le X^y$. For some $\xi=\xi(k,y,\omega)>0$,
\begin{equation}\label{eq:products}
      \sum_{q\le X^\omega}E(q)\ll X^{1-\xi},
      \qquad E(q)\ll X^{1-\xi}/q
              \quad(q\le X^\omega,\ q\text{ cubefree}).
\end{equation}
Fixed constant factors in the length bounds are allowed.
\end{thm}

For $y=1/3$ take $k=5$ to get $33/65=1/2+1/130$.
No comparison between $A$ and $B$ is required.
For example one may take three intervals of equal length
and put any coefficients of squared norm at most $Y$ on
the third, by Cauchy's inequality. For the unweighted
ternary divisor function at prime moduli, Fouvry, Kowalski
and Michel \cite[Theorem~1.1]{FKM3} obtained $1/2+1/46$.
For the above square mean, \cite[Corollary~1.2]{Huixi}
already gives a level above $1/2$ for every $y<1/2$,
individually for every modulus and with the third variable
in an arbitrary progression with invertible step.
The point of \eqref{eq:omega} is an explicit exponent
when this variable lies near zero.

\subsect{Primes in a fixed class}
Write $P$ for the prime indicator. Fix a nonzero integer $a$.
For an interval $\mathcal I\subset(x,2x]$ write
\[
 D_q(f;\mathcal I)=\sum_{n\in\mathcal I}f(n)
     \left(\ind_{n\equiv a\bmod q}
                      -\frac{\ind_{(n,q)=1}}{\ph(q)}\right).
\]
For a product of three distinct primes use the decreasing
order $u\ge v\ge w$ of their logarithms to base $x$.
Define the indicators $T_4,T_3$ by the following tests
on such products. They vanish on all other integers.
\begin{equation}\label{eq:T}
 \begin{array}{lll}
       T_4& |u-1/2|\le\delta,& v-w\le2\delta,\\
       T_3& u-v\le2\delta,& v-w\le2\delta.
 \end{array}
\end{equation}

\begin{thm}\label{th:triples}
For $0<\eps<\delta\le1/386$ fixed and every $A>0$,
\begin{equation}\label{eq:triples}
  \sum_{\substack{q\le x^{1/2+\delta-\eps}\\ (q,a)=1}}
      |D_q(P-T_4-8T_3;\mathcal I)|
              \ll_{a,A,\delta,\eps}x(\log x)^{-A}
\end{equation}
uniformly for a common interval $\mathcal I$.
\end{thm}

Thus an estimate of the same strength for the single
nonnegative weight $T_4+8T_3$ is equivalent to one for
primes. This is a question about a fixed residue class
with absolute values inside the sum over all moduli
coprime to $a$. Theorem~\ref{th:products} has two interval
variables. Applying it with prime weights on these variables
would need a further argument. Neither of the two triple
estimates is proved here.

\begin{thm}\label{th:primes}
Let $Q=X^{1/2+\delta}$ and give $Q<q\le2Q$, $(q,a)=1$,
probability proportional to $1/\ph(q)$. Put
\[
           Z_q=\frac{\ph(q)\pi(X;q,a)}{\pi(X)}-1.
\]
Write $L=\log X$ and let $\omega$ denote Buchstab's function.
Suppose $\delta=\delta(X)\to0$ and $\delta L/\log L\to\infty$.
Then
\begin{equation}\label{eq:quartic}
      \limsup_{X\to\infty}\frac{\E|Z_q|}{\delta^4}
         \le 6400\omega(5).
\end{equation}
The coefficient lies between $3593.29$ and $3593.32$.
For each fixed $A>0$, outside $O_{a,A}(Q L^{-A})$ moduli,
\begin{equation}\label{eq:moving}
      -\left(\tfrac{124}{3}+o(1)\right)\delta^2
       \le Z_q\le\left(\tfrac{37165}{16}+o(1)\right)\delta^3 .
\end{equation}
\end{thm}

For instance one can take $\delta=(\log L)^{3/2}/L$.
The coefficient in \eqref{eq:quartic} is for the upper
bound. Theorem~1.4 of \cite{QuotientLaw} gives the fourth
power in this regime. Here we retain the constants using
a dispersion estimate for lifting a residue class by a
composite divisor, and integrate the distance to the
closest partition. Neither this calculation nor the
individual bounds use a distribution theorem for prime
factors of the quotient $(P-a)/q$ at primes $P$.

That distinction matters in comparing results.
For fixed $a$, Karalis and Cleveland \cite[Theorem~1.1]{KC}
already give $\E|Z_q|\ll_{a,\eps} L^{-1/2+\eps}$ and the
same bound on $|Z_q|$ outside $O_{a,A,\eps}(QL^{-A})$
exceptions on every dyad $Q\le X^{1-\eps}$. Their estimate
is stronger at a fixed positive excess exponent. Estimates
using Hughes \cite[Theorem~36]{Hughes} in
\cite[Theorem~2.2]{QuotientLaw} also give an extra gain
in part of the shrinking range.
For comparison with the weights of \cite[Theorem~2.1]{Levels}
and the distinction made in \cite[Theorems~2.1 and~2.2]{LiH},
we give numerical bounds at fixed widths in
Section~\ref{sec:estimates}. These illustrate the costs
of the positive corrections alone. The comparison in
\cite[Proposition~11.2]{QuotientLaw} uses wider families
of triples at $\delta\le1/4000$. We use the selection in
\cite[Proposition~12.1]{Levels}, with inputs from \cite{Profiles}.

\subsect{How the arguments fit together}
Expand a moment in additive characters on the two sides.
Averaging both centres, as in \cite[(7)]{Huixi}, imposes
two equations. We keep the centres fixed. A word in two
additive groups specifies the trace at each list of
frequencies. At a prime we open the last factor and follow
a phase through several visits to a pole.
At a prime power the third power in a stationary equation
outweighs the contributions from two neighbouring variables.
These two calculations give the local bounds in
Sections~\ref{sec:words}--\ref{sec:powers}.

For estimates of norms one may proceed directly from
Section~\ref{sec:centres} to Section~\ref{sec:norm}.
The intervening sections determine what is lost by
unitary completion when the modulus has many prime factors.
For the prime count, the numerical step is
$\Omega_9(2/5+2\delta/5)\ge1/2+\delta$ up to $1/386$.
It disposes of a region with two large and two small
factors. The remaining contributions have exponents
near quarters, thirds and sixths.

\section{Complete traces and words}\label{sec:words}

Let $F$ be the unitary Fourier transform with entries
$q^{-1/2}e_q(xy)$, and $J_0$ inversion on units and zero
on nonunits, acting on functions. In
\[
  K_{q,c}(m,n)=\frac1q\sum_{u\in\U_q}e_q(mu+c/(nu))
                       \quad(n\in\U_q)
\]
we can change variables by $u\mapsto cu$. Thus
$K_{q,1}=FJ_0FJ_0$ and $K_{q,c}$ is a row permutation of
$K_{q,1}$. These identities give the contraction used above.
Dividing the two progressions by their steps changes only
$c$. We can work with intervals when convenient.

Let $M_a$ be multiplication by $e_q(ax)$. For two lists
of $k$ parameters define
\begin{equation}\label{eq:trace}
 T_{q,c}(\lambda,\mu)=\Tr\prod_{i=1}^k
              (M_{\lambda_i}K_{q,c}M_{\mu_i}K_{q,c}^*),
 \qquad
 w=\prod_{i=1}^k A(\lambda_i)B(\mu_i).
\end{equation}
The word is in the free product of two copies of the
additive group $\Z/q\Z$, unless another group is specified.
For an indicator $f$ put
$\widehat f(h)=q^{-1}\sum_x f(x)e_q(-hx)$.
Taking $f=\ind_I$, $g=\ind_J$ gives
\begin{equation}\label{eq:expansion}
 \mathcal S_k=\sum_{\lambda,\mu}
              T_{q,c}(\lambda,\mu)
              \prod_i \widehat f(\lambda_i)\widehat g(\mu_i),
\end{equation}
by expanding the diagonal matrices in the trace.
For a full prime power $d=p^e$ with $p^e\parallel q$, put
$u_d=(q/d)^{-1}\bmod d$. Then
\begin{equation}\label{eq:crt}
 T_{q,c}(\lambda,\mu)=
        \prod_{\substack{d=p^e\\p^e\parallel q}}
            T_{d,u_d^2c}(u_d\lambda,u_d\mu).
\end{equation}
Indeed, splitting $e_q$ and rescaling the summation unit
in each local sum gives the factor $u_d^2$ in $K$.
We use this convention throughout. The condition $w=1$
at any level is unchanged if all letters of one type are
multiplied by a unit.

\subsect{Reduction}
Letters with zero parameter are deleted. Consecutive
letters of the same type add. Cyclic rotations preserve the
identity test and are available in a trace. If a pair with
a zero entry is removed from $k>1$ pairs, merge the two
neighbours from the opposite list. Iterate, down to one pair
if necessary. Every remaining parameter is the sum of
the original entries in a nonempty block of its list.
The blocks for earlier deletions and the blocks still
present are disjoint. At a prime each deletion therefore
imposes an independent linear equation, and the remaining
parameters are free after those equations. An empty word
is characterized by one of $O_k(1)$ schemes imposing
\begin{equation}\label{eq:blocks}
  k+1\ \text{block sums equal to zero, with at least one
             block from each list}.
\end{equation}
Indeed the last pair must have both parameters zero.
Here and below the schemes retain the order of the deletions.
An arbitrary partition into blocks of sum zero need not
suffice.

\begin{prop}\label{prop:local}
Let $p$ be prime and $c$ a unit.
\begin{enumerate}
\item For $q=p$ and $w\ne1$, the complete trace is
$O_k(\sqrt p)$. It is $O_k(1)$ outside a union of
$O_k(1)$ linear subspaces of codimension at least $k$.
Each subspace has equations separate in the two lists,
with at least one independent equation in each.
\item For $q=p^e$, $e\ge2$, if the word modulo $p$ is nonempty,
then $|T_{q,c}|\ll_k q/p^2$.
\item At every prime power, if the word modulo $q$ is empty,
then $T_{q,c}=q+O_k(q/p)$. If it is conjugate to a single
nonzero letter, $T_{q,c}=O_k(q/p)$.
\end{enumerate}
\end{prop}

For the last part, extend $J_0$ to inversion fixing nonunits,
denoted $J$. Replacing $FJ_0FJ_0$ by the unitary $U=(FJ)^2$
costs $O_k(q/p)$ in the trace by telescoping, rank
and contraction. In the completed trace the two families are
a representation of the free product, given for $c=1$ by
$M_a$ and $UM_bU^*$. A single nonzero letter has trace zero.
This also explains why the empty word gives the main term.
Part~1 is proved in the next two sections. For Part~2,
the word specifies the reduction of a rational map instead
of a unitary product.

\subsect{A word of length four}
Consider parameters $(a,b,-a,-b)$ modulo a prime. If one
of $a,b$ is zero, the word is empty and the trace is $p+O(1)$.
If $a,b$ are nonzero the partial sums of the first list are
$0,a,0$. There is no interior return to the initial value.
The argument below gives $O(1)$. Now consider
$(a,b,-a,d,a,f,-a,g)$ with nonzero entries $a,b,d,f,g$.
The partial sums visit each of $0,a$ twice before closing.
A trace larger than a constant will require both $b+f=0$
and $d+g=0$. It is the restriction on the second list
in examples of this kind that we need to obtain enough
independent conditions.

\section{Opening the trace at a prime}\label{sec:poles}

We assume $p>\max(3,k)$, since the bounded primes can
be absorbed in the constants. Complete the matrix to a
unitary as in Section~\ref{sec:words}. A row permutation
scaling the index by $c$ changes the first frequencies to
$c^{-1}\lambda_i$ and removes $c$. Reduce the word cyclically.
The case of a single nonzero letter is already settled, so
write the remaining list as $r$ pairs $(a_i,b_i)$ with all
entries nonzero. We allow $r=1$.

The following proof uses the change of pole and the nearby
cycles calculation in \cite[Sections~3--5]{Huixi}. We describe
the changes in detail. Let $E$ be the prime field and use
the standard additive character $\psi$, extended by trace
to any finite extension $E'$. In a calculation over $E'$
write $Q=|E'|$. Set
\[
  s_i=\sum_{j=1}^i a_j,\quad s_0=0,\quad S=s_r,\qquad
  h_i(z)=\frac{z}{1-s_i z},\quad p_i=h_i^{-1}(\infty).
\]
Consecutive poles are distinct. The poles $p_0$ and $p_r$
can differ, and interior poles can coincide with either.

\subsect{Keeping the final permutation}
On the projective line define
\[
 R_a v(z)=v\left(\frac{z}{1-az}\right),\qquad
 C_b(x,y)=Q^{-1}\sum_{u\ne0}\psi(b/u+u(x-y))
              \quad(x,y\text{ finite}).
\]
Extend the kernel by zero in both arguments and write
$C_b^{[h]}(x,y)=C_b(h(x),h(y))$. As in \cite[(10)]{Huixi},
the completed trace at these parameters differs by $O(r)$ from
\[
 T^\flat=\Tr\prod_i R_{a_i}C_{b_i}.
\]
Indeed, conjugate by $FJ$ on the affine line and extend
the factors by zero at infinity. The first factors become
$JF^*M_{a_i}FJ$, differing from $R_{a_i}$ in at most three rows,
and the second become $FJM_{b_i}JF^*$, differing from
$C_{b_i}$ by a projection of rank one. This argument works
over every extension.

Moving the permutations past the first $r-1$ kernels gives
\[
    T^\flat=\Tr(B R_S C_{b_r}),\qquad
    B=C_{b_1}^{[h_1]}\cdots C_{b_{r-1}}^{[h_{r-1}]}.
\]
Let $v_t(z)=\psi(tz)$ at finite points and $v_t(\infty)=0$.
Opening the last kernel gives
\begin{equation}\label{eq:opening}
 T^\flat=\sum_{t\ne0}\psi(b_r/t)g(t),\qquad
 g(t)=Q^{-1}\langle v_t,B R_S v_t\rangle ,
\end{equation}
where the first entry in the pairing is conjugated.
There is no equation on either list of frequencies.

\begin{lem}\label{lem:point}
Fix $t\ne0$ algebraic over $E$. Over every finite extension
$E'$ of $E(t)$,
\[
                     g(t)\ll_{E,a,b,t} Q^{-1/2}.
\]
\end{lem}
\begin{proof}
For $r=1$, the phase $t(h_r(z)-z)$ has two distinct simple
poles, since $S=a_1\ne0$. The associated Artin--Schreier
sheaf is geometrically nontrivial. The trace formula and
the weight bound \cite[3.3.4]{Del} give the result.

For $r\ge2$ start with the middle extension of
$\LL_{\psi(t h_r)}$ on $\PP^1$ over $E(t)$. It has trace
function $R_S v_t$. We use \cite[Lemma~3.2]{Huixi},
which applies to a geometrically irreducible middle
extension of weights at most zero. Recall its hypothesis.
At a geometric point $v$, let $d_v$ be the generic rank
minus the dimension of the stalk and let $\rho_v$ be
the sum of the upper numbering breaks truncated at one,
with multiplicities. Thus $\rho_v\le d_v$. A point $w$
must have $\rho_w\ge1$ and $\rho_w\ge d_v$ at all $v\ne w$.
For a chart $h$ with pole $c'\ne w$, applying $C_b^{[h]}$
to the trace function, $b\ne0$, then produces the trace
function of another such middle extension up to an error
of bounded Euclidean norm over all extensions.
The drops off $c'$ are unchanged and
\[
                \rho'_{c'}\ge d_w+\rho_w-\rho_{c'}\ge d_w .
\]
This is the Fourier transform argument with a twist by
$\LL_{\psi(b/u)}$ between the transforms
\cite[Sections~3.2--3.3]{Huixi}, using the Fourier theory
of \cite{Lau}.

Initially $d_{p_r}=\rho_{p_r}=1$ and all other drops are
zero. At the first step, with chart $h_{r-1}$, the new
distinguished value is therefore at least two. We can
continue with charts $h_{r-2},\ldots,h_1$ because at each
step the new distinguished value dominates all other drops
and does not decrease. The errors stay bounded by contraction.
The final sheaf has rank at least two. Twisting on a common
lisse open by $\LL_{\psi(-tz)}$ preserves geometric
irreducibility, so there are no geometric coinvariants.
Compact cohomology in degrees zero and two vanishes,
and degree one contributes $O_{E,a,b,t}(\sqrt Q)$.
The omitted finitely many geometric points cost $O_{E,a,b,t}(1)$.
The Euclidean error paired with $v_t$ costs $O_{E,a,b,t}(\sqrt Q)$.
Divide by $Q$.
\end{proof}

\subsect{A family in the last variable}
Take the product of $r$ projective lines for $z_0,\dots,z_{r-1}$
and $r-1$ more for $u_1,\dots,u_{r-1}$. On it take the open
$V$ where $z_0,h_r(z_{r-1})$ are finite, and where for
$1\le i<r$ the two values $h_i(z_{i-1}),h_i(z_i)$ are finite
and $u_i\in\Gm$. The phase is
\begin{equation}\label{eq:phase}
 \Phi=t(h_r(z_{r-1})-z_0)+
 \sum_{i=1}^{r-1}\{b_i/u_i+u_i(h_i(z_{i-1})-h_i(z_i))\}.
\end{equation}
For $r=1$ the endpoints are on the same variable.
Let $\pi$ project $V\times\Af^1_t$ to the second factor.
The trace of $\cG=R\pi_!\LL_{\psi(\Phi)}(r)$ is $g(t)$ by
expansion of \eqref{eq:opening}. The Tate twist accounts for
the $r-1$ denominators in $B$ and the pairing denominator.

Let $P_t$ be wild inertia at zero and denote the restriction
of $\LL_{\psi(d/t)}$ to $P_t$ by $[d]$. These are distinct
characters, since a nonzero difference gives a simple pole.
The following consequence of \cite[Section~5]{Huixi} lets us
work just with these characters.

\begin{lem}\label{lem:weight}
Uniformly in the prime and the nonzero parameters,
$T^\flat\ll_r\sqrt p$ over $E$. If $[-b_r]$ does not
occur on the geometric generic stalks of any of the
cohomology sheaves of $\cG$, then $T^\flat\ll_r1$.
\end{lem}
\begin{proof}
On a dense open of $\Gm$ take the lisse pieces of the
weight filtrations of the cohomology sheaves
\cite[3.3.1 and 3.4.9]{Del}. At each closed point the
signed power sums of Frobenius eigenvalues are bounded by
Lemma~\ref{lem:point} over all extensions of its residue
field. Hence only pieces of weight at most $-1$ are needed
in the signed trace. In fact if
$\sum_\xi m_\xi\xi^n=O(B_0^n)$ for all $n\ge1$, with a
finite list of distinct nonzero $\xi$, the generating function
$\sum_\xi m_\xi\xi z/(1-\xi z)$ has no pole in $|z|<1/B_0$.
Every $\xi$ of larger modulus than $B_0$ thus has zero
net multiplicity. We make no assertion about the vanishing
of individual higher weight sheaves.

Over extensions of $E$ this gives $O_{E,a,b}(\sqrt Q)$
after summing \eqref{eq:opening}, using Lemma~\ref{lem:point}
at the finitely many missing points. Under the character
exclusion, each retained piece twisted by $\LL_{\psi(b_r/t)}$
has zero wild coinvariants, hence zero geometric coinvariants.
Degrees zero and two in compact cohomology vanish. Degree one
has weights at most zero by \cite[3.3.4]{Del}, giving
$O_{E,a,b}(1)$ over all extensions.

To make both constants uniform, use the polynomial of
\cite[Section~5.2]{Huixi} for the original product of $R$'s
and $C$'s, before moving any permutations. With cyclic $z_i$,
\[
 T^\flat=Q^{-3r}\sum_{\mathbf x\in(E')^{6r}}\psi\left(
  \sum_{i=1}^r\big\{b_i v_i+u_i(w_i-z_{i+1})
  +l_i((1-a_i z_i)w_i-z_i)+m_i(u_i v_i-1)\big\}\right).
\]
All indices in the cyclic trace are finite since each
$R_{a_i}C_{b_i}$ has zero column at infinity. Summation over
$l_i,m_i$ verifies the formula even at the excluded poles.
By \cite[Theorem~10]{KatzB} the total compact Betti number
for this cubic sum is at most $3\cdot4^{6r}$. Apply the same
power sum argument over extensions, with twist $(3r)$ and
$B_0=\sqrt p$ or $1$. At degree one the bound is at most
$3\cdot4^{6r} B_0$.
\end{proof}

\section{Returns to a pole}\label{sec:returns}

The stronger estimate of \cite[Proposition~2.1]{Huixi}
uses a cut of a cycle with $S=0$ at a value of the partial
sums visited only once. There is then no interior pole at
infinity and only the trivial character occurs. We need
information even if every value is visited more than once.
The term $b_i/u_i$ at a return can give a new character.
It is important that its sign is prescribed and that the
same edge cannot give this character twice.

\begin{lem}\label{lem:characters}
Suppose that $S=0$ or that $s_i\ne S$ for $0<i<r$.
Set $I_0=\{0<i<r:s_i=0\}$. In each geometric generic
cohomology group of $\cG$ the only possible characters
of $P_t$ are
\begin{equation}\label{eq:allow}
                    \left[\sum_{i\in H} b_i\right],
                    \qquad H\subset I_0 ,
\end{equation}
including the empty sum. The action is a direct sum of
these characters.
\end{lem}

\begin{proof}
Use the strict henselization of the $t$-line at zero,
with generic and special points $\eta,o$. We start with
finite coefficients in the residue field of a finite
unramified extension of $\Q_3$ containing the $p$-th roots
of unity. In particular $p$ is invertible in the coefficient
field. Extend the sheaf in \eqref{eq:phase} by zero to the
product of projective lines on the generic fibre and take
nearby cycles $R\Psi$. The Tate twist plays no role for
inertia. We first prove the character assertion for the
cohomology of every nearby stalk over a closed special
point. This condition is preserved by subquotients and
extensions, since every finite collection of finite
representations of $P_t$ factors through a finite $p$-group.

\subsect{The two operations at infinity}
We recall precisely the triangle in
\cite[Lemma~4.2, (20)]{Huixi}. Use a projective coordinate $w$
over a base $Y$ separated of finite type over the trait, a
regular function $f$ on $Y$, and a constructible complex
$\mathcal B$ on $Y_\eta$. On the generic affine chart take
the phase $wf$ tensored with the pullback of $\mathcal B$,
and extend by zero at infinity. For $i:D=(f=0)\hookrightarrow Y$
the restriction of its nearby cycles to infinity is the
third term in a triangle with first two terms
\begin{equation}\label{eq:triangle}
 i_{o,*} i_o^* R\Psi_Y\mathcal B(-1)[-2]
    \ \longrightarrow\
 i_{o,*} R\Psi_D(i_\eta^*\mathcal B)(-1)[-2].
\end{equation}
Indeed, use the localization triangle on the special
fibre and project to $Y_o$. Integration along the affine
line with the linear phase is supported on $f=0$ and there
gives the twist and shift displayed. Smooth pullback on
the affine part gives the first term, proper comparison for
the whole line gives the second. These operations are
equivariant for inertia \cite[(1.4)--(1.7), p.~86]{IV}.
In particular the stalk vanishes for $f(o)\ne0$, where
$f(o)$ denotes the value at the special point in question.
For $f=\pm t$ the second term is zero and the result is
$R\Psi_Y\mathcal B(-1)[-1]$.

We may replace a model by any model agreeing in a
neighbourhood of the given point, by the stalk formula.
Thus the line used for \eqref{eq:triangle} can be filled
out away from infinity. A phase regular near the point
gives a lisse factor which comes out of nearby cycles and
contributes no inertia. When removing it we retain every
extension by zero, dropping only open conditions satisfied
at the point. In particular, if we state that a variable
has disappeared from the other factors, this includes
their domains near the point.

\subsect{Eliminating vertices where the incident charts are regular}
View the $z$'s as the vertices of a path. At a fixed nearby
stalk, mark vertices whose special value is a specified point
$P$ of $\PP^1$ and suppose first that the charts to be
processed are regular at $P$. For every corresponding edge
$i$ incident to a mark do the following, as in
\cite[Section~4.3]{Huixi}.
\begin{itemize}
\item At a finite value of $u_i$ remove the terms involving
the marked ends by regularity. Retain the extension by zero
at $u_i=0$.
\item At $u_i=\infty$ with a pole at the other end, write
the chart difference as $w+H$, where $w$ is the signed
coordinate with a pole and $H$ is regular. Replace $u_i$ by
$u_i'=(1+H/w)u_i$. This is an invertible change fixing
infinity. Remove $b_i/u_i$ by regularity. The term $u_i'w$
keeps its conditions at the pole and at infinity.
\item At $u_i=\infty$ with both chart values finite, remove
$b_i/u_i$ and use \eqref{eq:triangle} on $u_i$ with $f$
the chart difference. Unequal special values give a zero
stalk. For equal values, the first term deletes the edge,
leaving the two vertices distinct in the remaining model.
The second term contracts it, identifying the two vertices,
since the zero scheme is the diagonal.
\end{itemize}
In the last case the first term uses the stalk of the
remaining nearby cycles at the given point on the special
diagonal. Its generic variables are still independent.
For the second, pullback to the generic diagonal commutes
with extension by zero from an open. The operations change
only the individual $u_i$ or identify adjacent vertices of
the same special value. Deletion and contraction in a path
do not identify the ends of any remaining edge. Thus we can
use the procedure successively in the terms of the triangles.

If $S\ne0$, first mark the vertices with value $p_r$. All
interior charts are regular there by hypothesis. Perform
the preceding operations on all incident edges. The right
endpoint phase, if it has a pole, is now on a free vertex in
the coordinate $h_r$ and is removed by \eqref{eq:triangle}
with $f=t$. Indeed the left endpoint phase is regular at
$p_r\ne\infty$. If $S=0$ omit this step.

Now mark vertices at infinity and perform the same operations
on incident edges with $i\notin I_0$. These charts are regular
at infinity. A one-ended term retained from the previous
step at a chart pole can meet such a mark only for
$i\in I_0$. At an edge in $I_0$ the chart is the identity.
No such edge between two infinite vertices has been contracted.
The only remaining dependence on $t$ is therefore $-tw$
at the left end and, when $S=0$, $+tz$ at the right end,
whenever the respective ends are at infinity. The edges
at infinite vertices are of the form
\begin{equation}\label{eq:edge}
                     b_i/u_i+u_i(w-z),\qquad i\in I_0 ,
\end{equation}
with $w,z$ in left-to-right order. A term at a removed
end can be absent, and at $u_i=\infty$ the reciprocal term
can be omitted. For the changed variable $u_i'$ above,
the coefficient at the remaining infinite end is still
$\pm u_i'$ with the original sign.

\subsect{The left endpoint}
If the two phases are at the same vertex they cancel, with
the extension by zero retained. Otherwise the left vertex
carrying $-tw$ is free or has just one incident edge, directed
towards the right. For a free vertex apply
\eqref{eq:triangle} with $f=-t$. In the second case the
terms in $w$ combine into $(u_i-t)w$.
\begin{itemize}
\item At $u_i=\infty$ replace $w$ by $(1-t/u_i)w$.
This is invertible at the point, preserves the pole condition
and removes the left phase. No other factor depends on $w$.
\item At $u_i$ finite apply \eqref{eq:triangle} in $w$.
The stalk is zero if the special value of $u_i$ is nonzero.
For special value zero the first term leaves the nearby
cycles of the rest at $u_i=0$ on the special fibre. The
variable $u_i$ remains free on the generic fibre of that
model. The left phase is gone.
\item In the second term one imposes $u_i=t$ on the
\emph{generic} fibre. In particular $u_i\ne0$ there. This
contributes the base character $[b_i]$ and passes $-tz$
to the next vertex if present. At a finite vertex this is
regular. At infinity it has exactly the original form.
\end{itemize}
Twisting by a character from the generic point twists
the nearby stalk with its inertia action by that character,
as seen on the geometric generic fibre in the stalk formula.
Each continuation from the left therefore records a new
index of $I_0$ and removes the corresponding edge.

\subsect{The right endpoint}
If still present, proceed from the right. The coefficient is
now $t-u_i$, so the second term again imposes $u_i=t$.
It contributes $[b_i]$ and passes $+tw$ to the left.
If the phases meet they cancel. An edge already used for
a character has been removed. An edge left by the first
term on the left can be encountered again, with
$b_i/u_i-u_i z$ and special value $u_i=0$. Apply
\eqref{eq:triangle} in $z$ to this remaining model.
The first term stops the phase. The second contributes
$[b_i]$ with no new endpoint because $w$ was removed.
This edge gave no character on the left. If the operation
at $u_i=\infty$ stopped the left phase, it also stops
the right phase on this edge, by a change on the other
vertex. In all cases a given index contributes at most once.

After these operations the remaining models, including
their open conditions, are independent of $t$, up to the
characters collected. They have trivial inertia before
twisting by universal local acyclicity over a field
\cite[Example~1.7(a)]{IT}. The triangles now give
\eqref{eq:allow} at the original stalk.

\subsect{Passing to the family}
Let $N_0$ be the intersection of the kernels of the allowed
characters. It acts trivially on the nearby cohomology sheaves,
since the image of each $g-1$, $g\in N_0$, is constructible
and vanishes at every closed point. The quotient $P_t/N_0$
is a finite abelian group of exponent dividing $p$.
Its projectors are defined over the coefficient field.
The forbidden projectors vanish by the same stalk argument.
The proper nearby cycles spectral sequence gives the
assertion for compact cohomology on the geometric generic
fibre, using stability under extensions.

For coefficients modulo $3^{n+1}$ in the same integer ring
use the exact sequence with kernel the residue sheaf and
quotient the sheaf modulo $3^n$, as in
\cite[Section~4.3]{Huixi}. On every finite module the
invariants of $N_0$ are exact by averaging over a finite
$p$-group. Triviality on both ends of a short exact sequence
gives triviality in the middle. The projectors for $P_t/N_0$
lift since its order is a unit. Induction therefore gives the
same list at every level. Finiteness of compact cohomology at
each level permits passage to the inverse limit. Invert $3$
and extend scalars. Compact base change for $\pi$ gives the
lemma.
\end{proof}

\subsect{One test per component}
We can now count conditions. Extend $s_{i+r}=s_i+S$ and
$b_{i+r}=b_i$. Take the graph of \cite[Lemma~6.1]{Huixi}
on the indices modulo $r$, with an arrow $i\to j$ if
$i<j<i+r$ for some representatives with $s_i=s_j$.
Use connected components after forgetting orientations.
When $S=0$, each component is a level set of $s_i$.
When $S\ne0$ there is no directed cycle. In fact lifting
the successive indices of a simple cycle would advance
by $v$ periods with $1\le v<r$, forcing $vS=0$, impossible
since $p>k$.

Choose a vertex in each component, a source when $S\ne0$.
Rotate the pairs separately for each choice so the chosen
vertex has index $r$ or equivalently zero. In the case
$S\ne0$ a partial sum $s_i=S$ with $0<i<r$ would give
an incoming arrow. Thus Lemma~\ref{lem:characters} applies.
All indices in $I_0$ lie in the chosen component. By
Lemma~\ref{lem:weight} the trace is $O_r(1)$ unless
\[
                 b_r+\sum_{i\in H} b_i=0
                         \quad\text{for some }H\subset I_0
\]
at every chosen cut. This proves the assertion about the
eight letters in Section~\ref{sec:words}.

For $m$ components we obtain $m$ independent equations on
the $b_i$, by disjoint nonempty supports. A singleton
component is impossible since $b_r\ne0$, so $m\le r/2$.
A spanning forest gives $r-m$ independent conditions on
the $a_i$, even with $S$ fixed. In coordinates
$s_1,\ldots,s_{r-1},S$, remove leaves other than zero,
using the relation on each edge to solve for that leaf.
Together with the $k-r$ equations from deletion this gives
at least $k$ independent equations and at least one of
each type. There are only $O_k(1)$ choices of deletions,
forests, orientations and subsets. For all other estimates
of the reduced trace the first bound of Lemma~\ref{lem:weight}
suffices. This proves Proposition~\ref{prop:local}, Part~1.

\section{Prime powers and a degree inequality}\label{sec:powers}

At $p^e$, $e\ge2$, a third power in the stationary equations
has a useful consequence. It rules out all stationary curves
after reduction of a nonempty word. We first recall how the
equations arise, including the estimate we need for large $e$.

\subsect{Two initial coordinates}
Use $q=p^e$. By \cite[(26)--(28)]{Huixi} we have
\begin{align}
 T_{q,c}&=q^{-k}\sum_{x,n}e_q(f(x,n)),\notag\\
 f(x,n)&=\sum_{i=1}^k\left\{\mu_i n_i+
     \frac{c}{n_i}\left(\frac1{x_i-\lambda_i}
                               -\frac1{x_{i+1}}\right)\right\},
                   \label{eq:stationary}
\end{align}
where $x_i,x_i-\lambda_i,n_i$ are units and indices are
cyclic. Indeed, open $K,K^*$ with the variables $u_i,x_{i+1}$
in the formula before \eqref{eq:trace}. Summing the row
indices imposes $u_i=x_i-\lambda_i$.
Set $a_i=-\lambda_i$, $b_i=-c\mu_i$. Vanishing of the first
derivatives gives
\[
 y_i=\frac{c}{n_{i-1}x_i^2}=\frac{c}{n_i(x_i+a_i)^2},
 \qquad
 \frac1{x_{i+1}}=\frac1{x_i+a_i}-\frac{\mu_i n_i^2}{c}.
\]
Thus $n_i$ is determined, and each step of the stationary
equations in the initial coordinates $(x,y)$ is
\begin{equation}\label{eq:map}
 X'=x+a_i,\qquad h=1+\frac{b_i}{(X')^3y^2},\qquad
         (x,y)\longmapsto(X'/h,yh^2).
\end{equation}
All $x,y,X',h$ must be units. Write $N_m$ for the number
of fixed points of the composition modulo $p^m$ on this
domain. We use
\begin{equation}\label{eq:digits}
 |T_{p^{2m},c}|\le N_m,\qquad
 |T_{p^{2m+1},c}|\le pN_m\qquad(m\ge1).
\end{equation}

Here are details of the digit argument in
\cite[Section~6.1]{Huixi}. Sum the last $m$ digits of each
variable. By orthogonality the gradient must vanish modulo
$p^m$, giving the first inequality directly. In the odd
case, above each such class with representative $z$ there
remains, up to a unit phase,
\[
   p^{-k}\sum_{v\in\F_p^{2k}}
               e_p\left(p^{-m}\nabla f(z)\cdot v+Q_z(v)\right),
\]
where $Q_z$ is the quadratic part of the expansion at $z$.
If the polar form has nullity $d$, squaring and summing
over differences bounds this by $p^{d/2}$. The polar
form is the Hessian, also at $p=2$, by expanding the
unit denominators without division by two. Its kernel is
given by the linearized stationary equations. In those
equations the increments of $x_i,n_{i-1}$ determine those
of $n_i,x_{i+1}$, since the maps $n\mapsto c/n$ and
$x\mapsto 1/x$ have unit derivatives. Thus $d\le2$,
which proves \eqref{eq:digits}.

\subsect{No curve of fixed points}
We shall also use the next lemma over characteristic zero.

\begin{lem}\label{lem:height}
Over an algebraically closed field fix nonzero $a_i,b_i$
for $1\le i\le r$, a nonzero constant $\epsilon_0$ and an
integer $d>2$. There are $O_{d,r}(1)$ solutions with all
$y_i\ne0$ of
\begin{equation}\label{eq:cover}
 y_i-y_{i-1}=a_i x_i,\qquad x_{i+1}-x_i=b_i/y_i^d,
 \qquad x_{r+1}=\epsilon_0 x_1,\quad y_r=\epsilon_0 y_0 .
\end{equation}
\end{lem}
\begin{proof}
Suppose an irreducible curve of solutions exists and work
on its smooth projective model. Put $y_{r+1}=\epsilon_0y_1$,
$a_{r+1}=a_1$. Eliminating the $x$'s gives
\[
        \frac{b_i}{y_i^d}=
          \frac{y_{i+1}-y_i}{a_{i+1}}
                      -\frac{y_i-y_{i-1}}{a_i}.
\]
Denote by $Z_i,D_i$ the effective divisors of zeros and
poles of $y_i$, respectively. At any zero of $y_i$ of
order $l$, a neighbour must have a pole of order at
least $dl$. Hence
\[
       d Z_i\le D_{i-1}+D_{i+1},
       \qquad d\sum_i\deg D_i\le2\sum_i\deg D_i .
\]
The indices of the divisors are cyclic, even if $r=1,2$,
and $\deg Z_i=\deg D_i$. It follows that all $y_i$ and
then all $x_i$ are constant. This contradicts the choice
of a curve. A positive-dimensional solution set would
contain a curve, so the solutions are isolated. After
adjoining inverses for the $y_i$ the number of variables
and degrees are bounded in terms of $d,r$, and B\'ezout
gives the claimed uniform bound.
\end{proof}

To apply this, lift \eqref{eq:map} over an algebraic closure
of $\F_p$ for $p>3$ by writing $y=u^2$, $v=ux$.
The step first changes $v$ to $v+a_i u$ and then
$u$ to $u+b_i/v^3$ using the new $v$. A fixed point
returns to $(u,v)$ up to simultaneous sign. Thus in
\eqref{eq:cover} we have $d=3$, $\epsilon_0=\pm1$,
with the $x_i$ denoting successive $u$'s and the $y_i$
successive $v$'s. This is \cite[(29)]{Huixi}.
The lifted initial pair determines the original one.

Rotate the equations as needed. This is allowed because
$\epsilon_0^{-3}=\epsilon_0$. An $a_i=0$ identifies two
successive $y$'s, so the adjacent $b$'s can be added.
A $b_i=0$ permits the corresponding operation on the
$a$'s. Each eliminated coordinate is determined by the
remaining ones. We can drop the eliminated unit conditions
for an upper bound. With just one nonzero letter left,
the unchanged unit forces sign $+1$ and the remaining
nonzero increment forbids a fixed point. With both types
of letters left use Lemma~\ref{lem:height}. This proves
$N_1\ll_k1$ whenever the word modulo $p$ is nonempty.
The multipliers $-1,-c$ used in the two lists preserve
this condition.

Each initial pair has at most $p^{2(m-1)}$ lifts modulo
$p^m$. Equation \eqref{eq:digits} now gives
$|T_{q,c}|\ll_k q/p^2$. For $p=2,3$ use contraction and
enlarge the constant. This proves Part~2 of
Proposition~\ref{prop:local}. The argument does not require
simple stationary points, and gives no bound independent
of $e$ for the number of lifts of a multiple point.

\section{The main term at a prime and its powers}\label{sec:free}

\subsect{The empty word}
Work in the group algebra of the free product of two copies
of $G=\Z/q\Z$ with trace $\tau$ given by the coefficient of
the identity. In the notation of \eqref{eq:expansion} put
\[
 X=\sum_{a\in G}\widehat f(a)A(a),\qquad
 Y=\sum_{b\in G}\widehat g(b)B(b).
\]
Since $f,g$ are indicators, $X,Y$ are projections of traces
$\alpha,\beta$ in some order. They are free. Indeed, an
alternating product of elements from the two factor algebras,
each with trace zero, has zero trace since every term is a
nonempty reduced word. Replacing $T_{q,c}$ by $q\ind_{w=1}$
in \eqref{eq:expansion} gives exactly $q\,\tau((XY)^k)$.

For clarity we give the short resolvent calculation of
the classical formula $\tau((XY)^k)=P_k$ in the form of
the multiplicative transform argument of \cite{Haag}.
Assume $\tau(X)=\alpha$, $\tau(Y)=\beta$ by cyclicity.
In formal series put
\[
 u=\frac{t}{\alpha+t},\quad v=\frac{t}{\beta+t},\quad
 C=(1-uX)^{-1}-1=\frac{tX}{\alpha},\quad
 D'=(1-vY)^{-1}-1=\frac{tY}{\beta}.
\]
Multiplication in this order gives
\[
 (1-uX)\left(1-\frac{(C-t)(D'-t)}{t(1+t)}\right)(1-vY)
 =\frac{1-zXY}{1+t},\qquad z=\frac{t(1+t)}{(\alpha+t)(\beta+t)} .
\]
Invert this identity. The geometric series for the central
factor has order-zero term $1$, with $1+D'$ on the left
and $1+C$ on the right. Every positive power in that
series has zero trace with these outside factors, by writing
$1+D'=1+t+(D'-t)$ and likewise on the right, and using
alternation. The order-zero term with the outside factors
has trace $(1+t)^2$. Hence $\tau((1-zXY)^{-1})=1+t$,
giving \eqref{eq:series}. The same formula holds in the
two infinite cyclic factors of Section~\ref{sec:moments}
by bounded approximation. By convexity for $YXY$ in the
corner with normalized trace $\tau/\beta$,
\begin{equation}\label{eq:lower}
                 P_k\ge\beta\alpha^k .
\end{equation}
Lagrange inversion will be useful in the form
\begin{align}
 P_k&=\frac1k[u^{k-1}]
       \left(\frac{(\alpha+u)(\beta+u)}{1+u}\right)^k
       \notag\\
 &=\sum_{j=1}^k\frac1k\binom{k}{j}\binom{k}{j-1}
         \alpha^{k+1-j}\beta^j+O_k(\alpha^{k+1}\beta).
                         \label{eq:narayana}
\end{align}
All omitted monomials have total degree at least $k+2$
and contain both variables. Recall that $\beta\le\alpha$.

\subsect{Nonempty words at a prime}
After absorbing the steps, an interval of density $\gamma$
has Fourier coefficients bounded by $\gamma$, and by
$1/(2|h|)$ for nonzero representatives $|h|\le q/2$.
Their sum in absolute value is $O(L_q)$. At $q=p$ the
error from the empty word is $O_k(L_p^{2k})$ by rank.
All nonempty words outside the exceptional spaces in
Proposition~\ref{prop:local} give the same bound in total.
For each exceptional space take the suprema on $k$
pivot variables, including one on each side, and the sums
of absolute values on the rest. The result is at most
$O_k(\sqrt p\,\alpha^{k-1}\beta L_p^{2k})$. This proves
\eqref{eq:prime} at a prime.

\subsect{Lifting the block sums}
Let $q=p^e$, $e\ge2$. Words nonempty modulo $p$ cost
$O_k(q L_q^{2k}/p^2)$ in all by Proposition~\ref{prop:local}.
For a word empty modulo $p$, choose a reduction scheme
\eqref{eq:blocks} there. For each of its $k+1$ blocks of
size $s$ on a side of density $\gamma$, the total absolute
Fourier weight subject to the given constraint is
\begin{equation}\label{eq:lift}
 \ll_k
 \begin{cases}
 L_q^s\gamma &\text{if the block sum is zero modulo }q,\\
 L_q^s/p &\text{if it is zero modulo }p
                             \text{ but nonzero modulo }q .
 \end{cases}
\end{equation}
Fix $s-1$ frequencies for the first bound. In the second
case, with least absolute representatives the sum of the
block is a nonzero multiple of $p$. One frequency has
absolute value at least $p/s$ and belongs to a class
modulo $p$ fixed by the others. On this class beyond
$p/s$ the reciprocal bound sums to $O_k(L_q/p)$.
This proves \eqref{eq:lift}.

Call a block in the second case a defect. With no defect
the same scheme reduces the word to the identity modulo
$q$, so the error is $O_k(q/p)$ times a weight
$O_k(L_q^{2k}\alpha^k\beta)$. With two or more defects
use contraction and the saving $1/p^2$ in the weight.
With exactly one defect and at least one other block on
the side of density $\beta$, we get
$O_k(qL_q^{2k}\alpha^{k-1}\beta/p)$ even allowing the
subtracted main term. In the remaining case the defect
is the only block on that side. The $k$ blocks on the
other side are singletons, all zero modulo $q$.
The word modulo $q$ reduces to a single nonzero letter.
Use the rank bound $O_k(q/p)$ and the saving $1/p$
for the defect. These estimates prove \eqref{eq:pp}
and the case $q=p^2$ of \eqref{eq:prime}.

\section{A main term independent of position for every modulus}\label{sec:content}

When there are many primes, the $O_k(1/p)$ relative errors
from completing the local kernels to unitaries need not sum
to $o(1)$. Also, a list of small integer frequencies can
give words reducing differently at different primes.
We first make the identity test on the integers, retaining
the exact arithmetic trace for every word that passes it.

Retain the row and column densities $\gamma_1,\gamma_2$ in
their original order, and absorb the steps in $c$.
Reduce the frequencies in $T_{q,c}$ modulo $q$ as usual.
Use the identity test in $\Gamma=\Z*\Z$ to define
\begin{equation}\label{eq:content}
   \mathcal M_k=
     \sum_{w=1}\frac{T_{q,c}(\lambda,\mu)}q
                 \prod_{i=1}^k v_{\gamma_1}(\lambda_i)
                                  v_{\gamma_2}(\mu_i).
\end{equation}

\begin{thm}\label{th:content}
The series \eqref{eq:content} converges absolutely and
$\mathcal M_k\ll_k\beta\alpha^k$. For some
$\kappa_k,\eta_k>0$ the difference
$q^{-1}\mathcal S_k-\mathcal M_k$ is
\begin{equation}\label{eq:allerr}
 \begin{cases}
     O_k(q^{-\kappa_k})&\text{for all }q,\\
     O_k(q^{-1+o(1)}+q^{-\eta_k}\beta\alpha^k)
                              &\text{for cubefree }q .
 \end{cases}
\end{equation}
\end{thm}

Neither initial term enters $\mathcal M_k$. In this section
we prove absolute convergence and the first comparison.
We first establish the bound on $\mathcal M_k$.
Section~\ref{sec:centres} gives the second comparison.

\subsect{The cost of an extra coincidence}
We record the relative bound needed for small densities.
For a side of density $0<\gamma\le1$ let
$f_\gamma(h)=2\gamma/(1+\gamma|h|)\ge |v_\gamma(h)|$.
For each fixed $j\ge1$,
\begin{equation}\label{eq:conv}
    f_\gamma^{*j}(r)\ll_j
     \gamma\frac{(1+\log(1+\gamma|r|))^{j-1}}{1+\gamma|r|}.
\end{equation}
Indeed, convolve the inductive bound with $f_\gamma$.
For $\gamma|r|\le2$ split off $|h|\le4/\gamma$ and use
comparable denominators on the tail. Otherwise sum first
over $|h|\le|r|/2$ and $|r-h|\le|r|/2$ by harmonic
summation. On the remainder up to $2|r|$ both denominators
are $\gg\gamma|r|$. Beyond this, sum
$(1+\log(\gamma|h|))^{j-1}/|h|^2$. This gives the bound
at $j+1$.

It follows from \eqref{eq:blocks} that the total absolute
Fourier weight of empty words is $O_k(\beta\alpha^k)$.
Each block costs $O_k(\gamma)$, and both sides occur.
If a proper nonempty subset of size $l$ in a block of
size $s$ must sum to $r$, the weight in this block is
bounded by
\[
  f_\gamma^{*l}(r)f_\gamma^{*(s-l)}(-r)
             \ll_k \gamma^2(1+\gamma|r|)^{-3/2}.
\]
Suppose a sum of letters of one type cuts $j\ge1$ blocks,
meaning that it contains some but not all indices of each.
Full blocks contribute zero to the sum. The convolution
of these $j$ majorants at $r$ is
$\ll_k\gamma^{j+1}(1+\gamma|r|)^{-3/2}$, since one argument
has size at least $|r|/j$ and the other majorants have
mass $O_k(\gamma)$ each. Requiring $r=0$ thus saves
$\gamma$ over the ordinary bound. Requiring a \emph{nonzero}
multiple of $p$ saves $1/p$, by summing the decreasing
majorant over the positive multiples and their negatives.

\subsect{A coefficient detecting a nonempty word}
Suppose $|\lambda_i|,|\mu_i|\le H$, $H\ge2$, and $w\ne1$
in $\Gamma$. For some integer $D=D(k)\ge1$ we claim
\begin{equation}\label{eq:nonempty}
         |T_{q,c}(\lambda,\mu)|/q\ll_k
                   C_k^{\omega(q)} q^{-1/(6D)}H^{1/2}.
\end{equation}
For $p^e\parallel q$ write $u=(q/p^e)^{-1}$ modulo $p^e$.
In \eqref{eq:map} with the local data from \eqref{eq:crt}
write $x=us$, $Y=y^2/c$. Then the two operations in a pair
are
\[
  s\gets s-\lambda_i,\qquad
  h_i=1-\frac{\mu_i}{s^3Y},\qquad
               (s,Y)\gets(s/h_i,Y h_i^4).
\]
Here $y$ changes to $yh_i^2$. A fixed point satisfies
\[
             s_{\rm final}-s_{\rm initial}=0,\qquad
                             \prod_i h_i^2-1=0.
\]
Take the numerators in $\Z[s,Y]$ without cancelling
factors. All intervening denominators are units on the
admissible domain. The degrees and coefficient heights are
at most $D$ and $H^D$, increasing $D$ in advance to cover
the degrees also after replacing $Y$ by $y^2/c$. Indeed
the number of additions, multiplications and interchanges
of numerator and denominator is bounded in terms of $k$.

At least one numerator is nonzero. Otherwise in characteristic
zero, with $c=u=1$, the rational map \eqref{eq:map} for
the word would be the identity. Its lift in
\eqref{eq:cover} with $d=3$ would have returns up to sign
on a dense open. The lifted operations with just one letter
are birational, additive in their respective parameters,
and commute with simultaneous change of sign. Thus cyclic
reduction is allowed, and all intermediate open conditions
hold on a dense open. A single nonzero letter has no such
return there. A reduced cycle with both types has only
finitely many by Lemma~\ref{lem:height}. This proves the
claim.

Fix a nonzero coefficient of one such numerator and denote
its absolute value by $B$. Set $b_p=v_p(B)$. After the
substitution $Y=y^2/c$ with a unit lift of $c$ to $\Z_p$,
the monomials remain distinct and the coefficients change
by units. Thus the valuation of the content of this polynomial
in $s,y$ is at most $b_p$.

\subsect{Counting modulo prime powers}
A primitive polynomial in one variable over $\Z_p$ of
degree at most $D$ vanishes modulo $p^m$ on at most a
proportion $D p^{-m/D}$ of the residues, for $m\ge1$.
Indeed factor it over an algebraic closure. By multiplicativity
of the Gauss norm, the roots outside the unit disc together
with the leading coefficient contribute absolute value one
at each integral argument. Some root inside the disc must
be within $p^{-m/D}$, a condition imposing at most one class
modulo $p^{\lceil m/D\rceil}$ per root. A primitive constant
has no zero modulo $p$.

For a primitive polynomial in two variables take a coefficient
of the second variable primitive as a polynomial of the first.
It has valuation at least $\lceil m/2\rceil$ on a proportion
at most $D p^{-m/(2D)}$. Otherwise remove the content after
specialization and apply the one-variable estimate to the
second variable with at least half the precision left.
This bounds the total proportion by $2D p^{-m/(2D)}$.
Applied to the numerator above, this gives
\[
     N_m\ll_k p^{2m-(m-b_p)_+/(2D)},\qquad
     |T_{p^e,u^2c}(u\lambda,u\mu)|/p^e
                \ll_k p^{-(e-3b_p)_+/(6D)}\quad(e\ge2),
\]
where the second follows from \eqref{eq:digits} with
$m=\lfloor e/2\rfloor\ge e/3$.

For $e=1$ the same bound follows by contraction if $p\mid B$.
Otherwise the word is nonempty modulo $p$. In fact the two
operations on $s,Y$ are birational and additive in the
respective parameters over every field. For the second,
$s^3Y$ changes to $s^3Y-\mu_i$, which also verifies additivity
of the successive changes of $s$ and of the multipliers
$h_i$. Thus an empty word would give two identically zero
numerators modulo $p$, since every unreduced denominator is
still nonzero as a rational function. Now use the square
root bound in Proposition~\ref{prop:local}. Multiplying
and using $\prod_p p^{b_p}=B\le H^D$ proves
\eqref{eq:nonempty}.

\subsect{Truncating the Fourier series}
Realize the two intervals on the grid $q^{-1}\Z/\Z$ as
arcs with endpoints halfway between grid points. Convolve
on the circle with the Fej\'er kernel of order $H$ and
restrict back to the grid. The new functions take values
in $[0,1]$ and differ from the indicators in normalized
$\ell^1$ norm by $O(\log(2H)/H+1/q)$. Translation by $t$
changes $O(q|t|+1)$ values for $|t|\le1/2$ and the kernel
is $O(\min(H,1/(Ht^2)))$. Telescoping the normalized trace
and using trace norm duality with contractions gives the
same error up to a factor depending on $k$.

Expand the smoothed functions. The coefficient at $h$ is
$v_\gamma(h)(1-|h|/H)_+$ times the phase from the centre.
The sum of absolute coefficients is $O(\log(2H))$.
Nonempty words therefore cost at most the right hand side
of \eqref{eq:nonempty} times $O_k((\log(2H))^{2k})$.
For empty words both frequency sums vanish as integers,
so the phases from the centres disappear.

To remove the triangular multipliers, telescope inside
each block in \eqref{eq:blocks}. For a block of size $s\ge2$,
at a specified index, the absolute weight with value $h$
is bounded, by \eqref{eq:conv} with the majorant $f_1$, by
\begin{equation}\label{eq:tail}
      \ll_k \frac{(1+\log(1+|h|))^{s-2}}{(1+|h|)^2}.
\end{equation}
Singletons have $h=0$. Since $|T_{q,c}|\le q$, summing
against $\min(1,|h|/H)$ gives error
$O_k((1+\log H)^k/H)$. Taking $H$ comparable to
$q^{1/(8D)}$ and using $C_k^{\omega(q)}=q^{o(1)}$
gives the first error estimate in \eqref{eq:allerr}.

\section{A comparison on the scale of a moment}\label{sec:centres}

We now assume $q$ cubefree. We prove the second assertion
of \eqref{eq:allerr}, which with the bound on $\mathcal M_k$
implies Theorem~\ref{th:uniform}. The difficulty is that
the same word can be empty in every local factor for
different reasons. The order used to solve the linear
equations at the primes will allow us to distinguish two
different partitions.

\subsect{Exact interval coefficients}
Represent frequencies by integers in $(-q/2,q/2]$. For
an interval of density $\gamma$ with midpoint $z_0$,
possibly a half-integer, its coefficient at $h$ is
\[
  e_q(-hz_0)v_\gamma(h)\frac{\pi h/q}{\sin(\pi h/q)} ,
\]
where the ratio is one at zero. Extend the ratio by zero
outside the chosen representatives. It is bounded and
differs from one by $O(\min(1,h^2/q^2))$. For words empty
over the integers, the phases cancel. Telescoping the
ratios, using \eqref{eq:tail} and contraction, shows that their
contribution to $q^{-1}\mathcal S_k$ equals
$\mathcal M_k+O_k(q^{-1+o(1)})$. Indeed each term in the error costs at most
\[
 \ll_k \sum_{h\in\Z}
   \frac{(1+\log(1+|h|))^{k}}{(1+|h|)^2}
                        \min(1,h^2/q^2) \ll_k q^{-1+o(1)} .
\]
In the rest of the proof the word is nonempty over the
integers. Use the absolute coefficient bounds of
Section~\ref{sec:free}. Call the list of density $\alpha$
the first, regardless of its role in the trace.

\subsect{Only one active list}
If the first list vanishes, the second has nonzero integer
sum $s$. We claim
\begin{equation}\label{eq:only}
       |T_{q,c}|\ll_k q^{o(1)}(q,s).
\end{equation}
At $p\parallel q$ a nonzero single letter costs $O_k(1)$
by the rank bound. At $p^2\parallel q$ use
Proposition~\ref{prop:local}, Part~2, for $p\nmid s$,
and Part~3 for $p\mid s$ but $p^2\nmid s$. Otherwise
use contraction. The scalings in \eqref{eq:crt} preserve
these tests.

For $D\mid q$, the Fourier weight of a block with integer
sum a \emph{nonzero} multiple of $D$ is
$\ll_k q^{o(1)}/D$. Indeed one coordinate has size at
least $D/k$ and is prescribed modulo $D$ by the others,
as in \eqref{eq:lift}. Applying this to
$(q,s)\le\sum_{D\mid q,\,D\mid s}D$ gives a total
$O_k(q^{-1+o(1)})$ after normalization.

For $k=1$ the same conclusion holds for all nonempty
words. Here $|T_{q,c}|\ll q^{o(1)}(q,\lambda_1,\mu_1)$.
At a prime there is no exception in Part~1 for a nonempty
word, as both lists would vanish. At a square the only
extra case to check has local frequencies $pl,pm$ with
$(l,m)\not\equiv(0,0)\bmod p$. Equation
\eqref{eq:stationary}, with local unit $c'$, gives
\[
   \sum_{x,n\in\F_p^\times}e_p(mn+c'l/(nx^2))
       =p\#\{t\in\F_p^\times:mt^2+c'l=0\}-(p-1).
\]
Use $t=nx$ and sum over $n$. This is $O(p)$ also at $p=2$.
Sum the gcd bound using any nonzero integer coordinate.

\subsect{Pivots}
Suppose $k\ge2$ and some first coordinate is nonzero.
Write $\alpha=q^{-a}$, $\beta=q^{-b}$ and $g=ka+b$.
It suffices to treat $g\le1$. If $g>1$, divide $a,b$ by
$g$ in the \emph{upper bounds} $\min(q^{-u},1/(2|h|))$
on the coefficients, where $u=a$ or $b$ and the reciprocal
is omitted at $h=0$. This only enlarges the bounds, and
$g=1$ will give $O_k(q^{-1+o(1)})$. In particular
$0\le a\le b$ and $a\le1/(k+1)$ below.

For each $p^e\parallel q$, $e=1,2$, apply
\eqref{eq:crt}, Proposition~\ref{prop:local} and
\eqref{eq:blocks}. We can majorize the absolute trace
by a sum of $O_k(1)$ terms of the following types,
each with the indicator of its equations modulo $p$.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Type & Cost & Rank & Further information\\
\midrule
$O$ & $1$ & $0$ & none\\
$V$ & $p^{e/2}$ & $\ge k$ & at least one equation per list\\
$W$ & $p^e$ & $k+1$ & block equations, both lists present\\
\bottomrule
\end{tabular}
\end{center}
The equations are homogeneous, separate in the two lists.
Type $V$ is needed only for $e=1$. At type $W$ retain the
partition into blocks. Fix a choice of terms at all primes.
The total number of choices and the product of constants
are $q^{o(1)}$. Give each prime weight $e\log_q p$,
so the weights sum to one.

Use an order of coordinates common to all primes. Eliminate
at each prime so that each pivot is prescribed by earlier
coordinates in this order. If a coordinate of density
$q^{-u}$ is a pivot on a set of primes of weight $\tau$,
it is prescribed modulo their product $D\ge q^{\tau/2}$.
The sum of its absolute coefficients, given earlier values,
is thus
\begin{equation}\label{eq:pivot}
     \ll q^{-u}+L_q/D\ll q^{o(1)}q^{-\min(u,\tau/2)} .
\end{equation}
Separate a representative of smallest absolute value
and use the reciprocal bound on the rest. Sum in reverse
order to multiply these bounds. We can put a chosen nonzero
integer coordinate first in its list. Any pivot there
imposes the zero class and the cost improves to
$O(q^{o(1)}q^{-\tau/2})$.

If $b\ge1/2$, each second-list pivot saves $p^{e/2}$
at the primes where it occurs. This suffices for $V$
and for $W$ with at least two second-list blocks.
At the other $W$ primes each first-list coordinate is
zero modulo $p$. Put the chosen nonzero coordinate first.
It saves the missing $p^{e/2}$ there. This gives
$O_k(q^{-1+o(1)})$ after normalization.

\subsect{Distinguishing two partitions}
Suppose $b\le1/2$. In \eqref{eq:pivot} we may always
save $u\tau$ in the exponent, thus $p^{eu}$ per pivot.
This gives a normalized bound $q^{-g+o(1)}$.
The extra savings in the exponent per unit of prime
weight are at least
\[
               1-g\quad(O),\qquad 1/2-a\quad(V),
                         \qquad 0\quad(W).
\]
Indeed $V$ has at least $k-1$ pivots besides a second-list
pivot, and $W$ has $k$. A $W$ partition with two or more
second-list blocks saves a further $b-a$. With just one,
placing a nonzero first-list coordinate first gives the
extra $1/2-a\ge1/6$.

Write $T$ for the weight of $V$ and $W$ together.
If $T\le1/(4k)$ and $g<3/4$, use the saving from $O$.
If $T\le1/(4k)$ and $g\ge3/4$, then
$b\ge a\ge1/(4k)$. Every pivot saves $\tau/2$ in
\eqref{eq:pivot}. Since $k\ge2$, this covers every
local cost and gives $q^{-1+o(1)}$ after normalization.

Suppose $T>1/(4k)$. If $V$ has weight at least $1/(8k)$,
its extra saving suffices. Otherwise one partition at $W$
has weight $t\ge t_0=1/(8kL)$, where $L$ is the number
of possible partitions. For $b-a\ge t_0/8$ apply the
preceding extra savings to this partition. Thus assume
$b-a<t_0/8$, in particular $b<0.35$.

If $a<t_0/8$ or $t\ge0.9$, then $t/2>b$ by a margin
depending only on $k$. Retain only the equations of this
partition. Each block costs at most $q^{-u+o(1)}$ by
\eqref{eq:pivot}. One block must have nonzero integer sum,
as otherwise the word is empty over the integers. Its sum
is divisible by the product of the primes of the partition,
so this block costs at most $q^{-t/2+o(1)}$, as in the
proof following \eqref{eq:only}. This gives a power saving.

It remains that $a\ge t_0/8$ and $t<0.9$. If $O$ has
weight at least $1/40$, any pivot for our partition has
weight $\tau$ between $t_0$ and $1-1/40$. If $V$ has
weight at least $1/40$ its own saving suffices. Otherwise,
when both have weight below $1/40$, another $W$ partition
has weight at least $1/(20L)$. There are two coordinates
of the same list joined in one partition and separated in
the other. Put them last in their list. The pivot of each
block is its last coordinate. The penultimate coordinate
is therefore a pivot for exactly one of these partitions.
Again $\tau$ stays away from zero and one in terms of $k$.
In either case with such a pivot its extra saving is
\[
   \min(u,\tau/2)-u\tau
         =\min\{u(1-\tau),(1/2-u)\tau\}\gg_k1 .
\]
There is no need to specify a nonzero first coordinate
in this last argument. Absorbing the subpolynomial factors
in the power savings gives \eqref{eq:allerr}.

\section{How many prefixes survive?}\label{sec:prefixes}

For a word $w$ write $d(w)$ for the number of distinct
values of its prefixes in the group being used. Take the
prefixes before cancelling any letters, including the identity,
and evaluate each by the group law. Write $d_p$ for the
count in the free product over $\F_p$. For example, the
empty word given by parameters $(a,0,-a,0)$ has $d_p=2$
if $p\nmid a$, and $d_p=1$ otherwise.

\begin{prop}\label{prop:prefix}
If $q=p^e$ and the word is empty in the free product over
$\Z/q\Z$, then
\begin{equation}\label{eq:prefix}
              q^{-1}T_{q,c}=1-\frac{1+d_p}{p}+O_k(p^{-2}).
\end{equation}
The constant is uniform in $e$.
\end{prop}
We may assume $p>3$ and $c=1$, since a simultaneous unit
scaling of the first list preserves the prefix count.
Two different arguments give the same coefficient.

\subsect{Two missing directions at a prime}
Suppose $q=p$. Write $\mathbf e$ for the normalized constant
vector, $\delta$ for the unit mass at zero and $P_v$ for
projection onto a unit vector $v$. Since $FJ$ interchanges
$\mathbf e,\delta$, the unitary $U=(FJ)^2$ fixes both.
Exactly,
\[
           K=U(1-P_{\mathbf e})(1-P_\delta).
\]
The two projections need not commute. Represent the group by
$V_{A(a)}=M_a$, $V_{B(b)}=U M_b U^*$. Every $V_g$ fixes
$\delta$. On moving the unitaries to the right in the trace,
the two factors following each letter become
$1-P_\delta$, $1-P_{V_g\mathbf e}$ in one order or the other,
where $g$ is the prefix ending in that letter. The final
unitary is $V_w=1$. The last prefix accounts for the identity.

We claim that for every nonempty reduced word $h$ of length
at most $4k$,
\begin{equation}\label{eq:overlap}
                    |\langle\mathbf e,V_h\mathbf e\rangle|
                                       \ll_k p^{-1/2}.
\end{equation}
This suffices. The $1+d_p$ vectors just listed, indexed by
$\delta$ and the distinct prefixes, have pairwise inner
products $O_k(p^{-1/2})$ for different indices, since also
$\langle\delta,V_g\mathbf e\rangle=p^{-1/2}$. Expand the
product of the complements. Terms using at most one index
give $p-(1+d_p)$ by idempotence. Every trace with at least
two different indices has a cyclic product of inner products
with at least two changes of index. It contributes $O_k(p^{-1})$,
giving \eqref{eq:prefix}.

\subsect{Proof of \eqref{eq:overlap}}
Conjugate by $FJ$ as in Section~\ref{sec:poles}, changing
$\mathbf e$ to $\delta$. The $A$'s become permutations
given by completed inversion, translation and completed
inversion. A nonzero $A$ sends $\delta$ to a mass away
from zero, settling words without $B$. Each $B(b)$ becomes
$C_b+P_{\mathbf e}$ on the affine line.
Act from right to left. At the first $B(b)$ we have a
unit mass at some $z_0$. Its image under $C_b$ is
\[
                        p^{-1}S_p(b(z-z_0)).
\]
Up to sign this is $p^{-1/2}$ times the trace function
of the translated and scaled normalized Kloosterman sheaf.
The projection term has Euclidean norm $p^{-1/2}$.
The sheaf is geometrically irreducible of rank two.
Its drop at $z_0$ is one, with tame monodromy there,
and both breaks at infinity are $1/2$ by Deligne's theorem
and the local monodromy calculation in
\cite[4.1.1, 4.1.2 and 7.4.3]{KatzG}. Indeed total
wildness and Swan conductor one allow only one break.
Thus the distinguished point of Lemma~\ref{lem:point}'s
change of pole argument is infinity, with $\rho_\infty=1$.

Each following $A(a)$, $a\ne0$, acts on the arguments
as $z\mapsto z/(1-az)$ except at boundedly many points,
moving the distinguished point to a finite one. On the
scaled trace functions the exceptions have Euclidean
norm $O_k(p^{-1/2})$. We can apply the change of pole
lemma to the next $C_b$ in the affine chart with pole
at infinity. The new distinguished value dominates
all other drops and is at least two, since the initial
distinguished drop is two. The projection $P_{\mathbf e}$
on any scaled trace function at this stage contributes
$O_k(p^{-1/2})$ in Euclidean norm, by the complete sum
bound for a geometrically irreducible sheaf of rank at
least two and weights at most zero. Existing errors are
acted on by the full unitaries.

For uniformity, consider one of the Fourier transforms in
\cite[Lemma~3.2]{Huixi}. If the initial rank is $f$ and
the transformed rank $h$, then $h$ is bounded by the
sum of all drops and Swan conductors of the initial sheaf,
by \cite[(14)]{Huixi}. By the inverse formula the sum
of these quantities for the transform away from the pole,
plus the total excess of breaks above one at the pole,
equals $f$. At the pole the drop is at most $h$ and the
Swan conductor at most $h$ plus that excess. Hence the new
total is at most $f+2h$. Taking the middle extension of
a twist by $\LL_{\psi(b/u)}$ adds at most $2h$ to the total,
since the only new ramification is of break one at zero.
There are boundedly many transforms in terms of $k$.
Thus all ranks, the errors at omitted points and the
cohomological dimensions for the complete sum bound
are controlled in terms of $k$, the last by
Grothendieck--Ogg--Shafarevich. The final coefficient at
zero is $O_k(p^{-1/2})$ from the scaled trace function
and the Euclidean errors. This proves \eqref{eq:overlap}.

\subsect{An orthogonal decomposition at higher powers}
Suppose $e\ge2$. For $(t,s)\in\F_p^2$ use the space of
functions supported on $m\equiv t\bmod p$ with
$f(m+q/p)=e_p(s)f(m)$. The spaces are orthogonal of
dimension $q/p^2$. The support condition is preserved by
this translation. The actions on their indices are
\[
 M_a:(t,s)\mapsto(t,s+a),\quad F:(t,s)\mapsto(-s,t),\quad
 J_0:(t,s)\mapsto(t^{-1},-t^2s)\quad(t\ne0),
\]
and $J_0$ kills $t=0$. The last formula follows by expanding
$(m+q/p)^{-1}$ modulo $q$. Thus $K$ kills the complement
of the torus $\T=\{ts\ne0\}$ and is unitary on the sum of
the spaces there, acting on their indices by
\[
                  (t,s)\mapsto(s^2t^3,1/(st^2)).
\]
Here extend the unitary by the identity off this sum,
calling the result $U$. If $\Pi$ is projection onto the sum
then $K=U\Pi=\Pi U$. Form $V_g$ using this $U$. It permutes
the spaces, with action on indices factoring through the
word modulo $p$. As at a prime, moving unitaries to the right
gives a product of the projections $V_g\Pi V_g^*$.
They commute since they keep or delete whole spaces.
Consequently we have the exact formula
\begin{equation}\label{eq:grid}
               T_{q,1}=(q/p^2)\#\bigcap_g V_g\T ,
\end{equation}
where $V_g$ on the right means the permutation on indices
and $g$ runs over the $d_p$ different prefixes.
This identity also holds for $p=2,3$ since the computation
on these spaces uses no division by two or three.

\subsect{Counting the intersection}
Consider the tree with vertices the left cosets of the two
factors in a free product, and edges $g$ joining $gA$ to
$gB$, where $A,B$ denote the factor groups. It is connected
by reduction and has no cycle since a simple cycle would
give a nonempty alternating reduced word equal to one.
Here take the two factors over $\F_p$. The distinct prefixes
form a connected subtree of edges and can be added in order
of first appearance. The identity edge admits $(p-1)^2$
indices.

From an old edge $g$ adjacent to a new one $g'$, work in
coordinates transformed by $V_g^{-1}$. In the order $x=s$,
$y=t$, a transition to a neighbouring edge acts on admissible
indices by one of
\[
    (x,y)\mapsto(x+a,y),\qquad
    (x,y)\mapsto(x/h,yh^2),\quad h=1+b/(x^3y^2).
\]
Here the parameters have the sign for the inverse of
the right multiplication between labels. This follows
by conjugating the translation by the permutation for $U$.
The transition fails the torus condition precisely when
$x+a=0$ or $x^3y^2+b=0$, respectively. For instance in
the second case the intermediate translation after $U^*$
leaves the torus and $U$ then fixes its output. Each
failure set has $p-1$ elements, since in the second case
we may count in the coordinates after $U^*$. Different
transitions at the same vertex have disjoint failure sets
starting on the torus.

We show that among these $p-1$ indices failing at $g'$,
only $O_k(1)$ already fail an old condition. Fix such an
old edge and take the path towards it from the vertex
shared by $g$ and $g'$. The first old edge of this path
satisfies its condition. This holds for $g$ by the choice
of coordinates, and for any other first edge by disjointness
of failures at that vertex. Its change of coordinates
is a permutation. Stop at the first subsequent edge failing
the condition. We thus have a reduced path from $g'$ to
a failing edge, with both ends failing and every interior
edge admissible. There are $O_k(1)$ choices of path.

Lift its interior indices by $u^2=y$, $v=ux$ over an
algebraic closure. In the two kinds of transition the changes
alternate between
\[
                   v\gets v+a u,\qquad
                   u\gets u+b/v^3.
\]
At either end failure means that the changed coordinate
becomes zero, the unchanged one being nonzero. Reverse
the first step by negating its parameter. We need no
transition formula outside the torus. Thus we count open
chains of at least two alternating changes with these
boundary conditions.

Write $v_i$ for the successive nonzero values of $v$
at changes of $u$. At each, $u_{i+1}-u_i=b_i/v_i^3$.
Each nonzero $u$ in this equation can be expressed by a
difference of adjacent $v$'s divided by a nonzero parameter.
At a boundary a neighbouring $v$ may be prescribed zero,
or the exterior $u$ may be prescribed zero, in which
case its term is absent. Every nonzero $v$ occurs at a
change of $u$, and every nonzero $u$ at a change of $v$,
by alternation and the two boundary zeros.
On a curve of solutions the divisors of the $v_i$ would
therefore satisfy
\[
                          3Z_i\le D_{i-1}+D_{i+1}
\]
as in Lemma~\ref{lem:height}, omitting missing or prescribed
zero neighbours. Summing degrees forces all these coordinates
to be constant, and the $u$'s are then determined. B\'ezout
again bounds the number of solutions by $O_k(1)$. Each
lift determines its original index. This proves the
overlap estimate for failure sets.

We have lost $p-1+O_k(1)$ indices for each of $d_p-1$ new
edges. Thus the intersection in \eqref{eq:grid} has size
$(p-1)^2-(d_p-1)(p-1)+O_k(1)$, completing the proof of
Proposition~\ref{prop:prefix}.

\section{The Bernoulli projection and the sparse limit}\label{sec:limits}

By expanding \eqref{eq:model} we get the series
\begin{equation}\label{eq:F}
 F_k(\alpha,\beta;\rho)=
        \sum_{w=1}\rho^{1+d(w)}\prod_{i=1}^k
                            v_\alpha(\lambda_i)v_\beta(\mu_i)
                       \qquad(w\text{ in }\Gamma).
\end{equation}
To verify it, let $\tau_0(H)=\E\langle\delta_1,H\delta_1\rangle$.
This is a trace on the products in question. For finite
convolution supports, in the sum of $\E[H_{1,g}J_{g,1}]$
use right translation by $g^{-1}$ and invariance in law
of $D$ to obtain $\E[J_{1,g^{-1}}H_{g^{-1},1}]$.
Fej\'er approximations to $X,Y$ converge strongly with
bounded norms, giving the same conclusion for $X,Y$.
Hence $\tau_0((X D Y D X)^k)=\tau_0((X D Y D)^k)$.
In this last expression use the approximations again.
For a word contributing to the identity coefficient, the
sites visited at the $D$'s are the inverses of the successive
prefixes, since the total product is the identity.
Each distinct site contributes $\rho$ by independence.
Absolute convergence proved in Section~\ref{sec:content}
allows passage to the limit. The formula also shows symmetry
in the two densities by cyclic rotation by one letter and
exchange of factors, since a rotation translates the set
of prefixes of a closed word. The same majorant gives
continuity on $[0,1]^3$, with $v_0=0$.

\subsect{Proof of Theorem~\ref{th:bernoulli}}
For an empty word over the integers, the normalized local
factor in \eqref{eq:content} equals
\[
     (1-1/p)^{1+d(w)}
         +O_k\left(p^{-2}+p^{-1}\ind_{d_p<d(w)}\right)
\]
by Proposition~\ref{prop:prefix}. Unit changes in the lists
preserve the local prefix count. Both quantities compared
have modulus at most one, so the error for their product
is bounded by the sum of the local errors. When $d_p<d(w)$,
a segment between two prefixes distinct over the integers
becomes empty modulo $p$. Reduce it first over the integers.
One of its nonzero letters must be divisible by $p$ or the
reduced word would still be nonempty. This letter is a sum
of a subset of one type, necessarily cutting a block.
There are boundedly many choices in terms of $k$.
By the bound following \eqref{eq:conv} the Fourier cost of all these
words is $O_k(\beta\alpha^k/p)$. The total error beyond
that of \eqref{eq:allerr} is thus
\[
           \ll_k\beta\alpha^k\sum_{p\mid q} p^{-2}
                         \ll_k \beta\alpha^k/P^-(q).
\]
Use \eqref{eq:F} and its symmetry to conclude.

\subsect{Leading walks}
For an empty word of $2k$ letters, $d(w)\le k$.
In the tree from Section~\ref{sec:prefixes}, now for
$\Gamma$, traverse the edge of the identity from its
$B$-vertex to its $A$-vertex, then the edge of the
first prefix in the opposite direction between types,
and continue through the prefix of length $2k-1$.
This walk closes since the last $B$-letter returns to
the identity. A zero letter gives immediate reversal.
Each edge in the walk is traversed at least twice.
This proves the bound.

If $d(w)<k$ there is an additional integer equation.
To see it, fix one reduction scheme \eqref{eq:blocks} and
let $L$ be the rational space cut out by its $k+1$
equations. Its dimension is $k-1$. Use as letters the
coordinate forms on $L$, in the free product of two
copies of the additive group of $L^*$. This universal
word is empty by the scheme. If its prefix subtree has
$d$ edges, at each vertex $v$ take a reference edge.
The differences from it to the other incident edges,
by right multiplication in that factor, use $\deg v-1$
forms. Every original coordinate form is the difference
of two such local labels, allowing the zero reference
label. The coordinates span $L^*$, so
\[
                    k-1\le\sum_v(\deg v-1)=d-1 .
\]
Thus this word has exactly $k$ distinct prefixes.

On specialization to fewer than $k$ prefixes, some segment
with nonempty universal reduction becomes empty. At least
one nonzero coordinate sum in that reduction becomes zero.
It cuts a block since sums of whole blocks vanish identically
on $L$. By \eqref{eq:conv} and the extra coincidence estimate,
the words with fewer than $k$ prefixes have total absolute
weight $O_k(\alpha^{k+1}\beta)$. All other words in
\eqref{eq:F} have the same Bernoulli weight. Consequently
\begin{equation}\label{eq:leading}
        F_k=\rho^{k+1} P_k+O_k(\alpha^{k+1}\beta)
\end{equation}
uniformly for $\rho\in[0,1]$.

Under the hypotheses of Corollary~\ref{cor:mp}, divide
\eqref{eq:bern} by $\beta\alpha^k=q^{-o(1)}$.
Equations \eqref{eq:leading} and \eqref{eq:narayana} give
\[
      \frac1N\sum_{i=1}^N(\sigma_i^2/\alpha)^k
         \ \longrightarrow\
        r^{k+1}\sum_{j=1}^k\frac1k\binom{k}{j}
                                  \binom{k}{j-1}\lambda^{j-1}.
\]
The sum is the $k$-th moment of $\mP_\lambda$
\cite{MP}. For $0<\lambda\le1$ this follows also by
integrating $x^k$ against
$\sqrt{(b-x)(x-a)}/(2\pi\lambda x)$ on $[a,b]$ with
$a=(1-\sqrt\lambda)^2$, $b=(1+\sqrt\lambda)^2$.
Indeed $x=1+\lambda+2\sqrt\lambda\cos t$ gives the
integral of $2x^{k-1}\sin^2 t/\pi$ from $0$ to $\pi$.
Taking the constant term of
$(1+\sqrt\lambda z)^{k-1}(1+\sqrt\lambda/z)^{k-1}
(1-(z^2+z^{-2})/2)$ gives the displayed sum.
The limit at $\lambda=0$ is one before the factor
$r^{k+1}$. These are exactly the positive moments of
the measure in Corollary~\ref{cor:mp}. The first moment
gives tightness, and each higher moment bounds the tails
for the preceding one. Compact support gives uniqueness,
proving the corollary.

\section{Simple prime factors in the sparse limit}\label{sec:sparse}

\subsect{Two local matrices}
With steps absorbed in $c$, take $|I|\sim|J|\sim q/\log q$
and $q=2p$ or $4p$ as in Section~\ref{sec:moments}.
The Chinese remainder theorem splits the entries into a
local factor at $2$ or $4$ and one at $p$, with unit
multipliers as in \eqref{eq:crt}. In the unique unit column
at $2$ the entries are $(-1)^{m+1}/2$. At $4$ they are zero
unless $m,n$ are both odd, when they equal
$-\chi_4(c'mn)/2$ for the local unit $c'$ and the nontrivial
character modulo four. Remove the separated signs.

For $2p$ the remaining submatrix at $p$ has lengths
asymptotic to $M,M/2$, for $4p$ to $M/2,M/2$. These are
progressions of steps one or two and lengths below $p$.
The singular values have a factor $1/2$ and we must add
zeros to reach $N$ observations. By Corollary~\ref{cor:mp}
at $p$, the two limits are
\[
   \frac12\delta_0+\frac12(x\mapsto x/2)_*\mP_\lambda,
      \qquad
      \lambda=\begin{cases}1/2&q=2p,\\1&q=4p.\end{cases}
\]
Their second moments are $(1+\lambda)/8$.

\subsect{A uniform leading term}
Let $\mathcal P_k$ denote the distinct partitions obtained
from the schemes in \eqref{eq:blocks}. For a partition
$\pi$ denote its row blocks by $A(\pi)$, and write $i,j$
for its numbers of row and column blocks. Write $G_d(q)$
for the product in Theorem~\ref{th:classification} taken
over $p\parallel q$. We claim that for every modulus,
\begin{equation}\label{eq:arblead}
 \mathcal M_k=\rho^{k+1}
       \sum_{\pi\in\mathcal P_k}\gamma_1^i\gamma_2^j
                        \prod_{C\in A(\pi)}G_{|C|}(q)
          +O_k\left(\frac{\beta\alpha^k}{\log(2/\alpha)}\right).
\end{equation}
The factors in $G_d(q)$ decrease with $d$ and equal one
at $d=1$. Thus for $\alpha$ bounded away from zero the
claim follows from the bound for $\mathcal M_k$.

Each partition describes a set of words with zero block
sums on the integers. Their union is the set of empty words.
Intersections for distinct partitions cost
$O_k(\beta\alpha^{k+1})$ in absolute Fourier weight.
Indeed a block from one partition cuts a block of the
other, since otherwise one partition coarsens the other
and both have $k+1$ blocks. Apply the estimate following
\eqref{eq:conv} with the extra sum zero.

Suppose $\alpha$ small. Take $z=c_0\log(2/\alpha)$ with
a sufficiently small absolute $c_0>0$ and let $D$ be the
product of the primes dividing $q$ up to $z$. Chebyshev's
bound gives $D\alpha\le1$. In \eqref{eq:content} replace
the normalized local factors at $p>z$ by $(1-1/p)^{k+1}$.
On words with $d(w)=k$ the argument of
Section~\ref{sec:limits} costs $O_k(\beta\alpha^k/z)$,
using $\sum_{p>z}p^{-2}\ll1/z$. The other words cost
$O_k(\beta\alpha^{k+1})$ by the leading walk calculation.
Thus we can make the replacement on the entire sum and
then sum over partitions with the same error.

Consider a block of size $s$ with $\gamma=\gamma_1$ or
$\gamma_2$. For any $r_l\bmod D$ of sum zero modulo $D$,
\begin{equation}\label{eq:classes}
  \sum_{\substack{\sum h_l=0\\h_l\equiv r_l\bmod D}}
                   \prod_{l=1}^s v_\gamma(h_l)
                        =\gamma D^{1-s}.
\end{equation}
To see this, project the indicator of the centred arc
$U$ of length $\gamma$ onto frequencies in each prescribed
class and integrate the product over the circle.
The projection for $r$ is
$D^{-1}\sum_{h\bmod D}e_D(-hr)\ind_U(t+h/D)$.
Since $D\gamma\le1$, these translates are disjoint up to
endpoints. Only equal translates contribute and the phases
cancel. The identity follows, using bounded Fej\'er
approximation and absolute convergence by block.

On an empty word each local trace at $Q=p^e$, $p\le z$,
depends only on the frequencies modulo $p$. This is clear
for $e=1$ and follows from \eqref{eq:grid} for $e\ge2$,
after absorbing the unit by scaling the first list.
Thus \eqref{eq:classes} and the Chinese remainder theorem
give the factor $\gamma_1^i\gamma_2^j$ times independent
local averages over lists with zero block sums modulo $p$.
The average is unchanged if taken over lists with zero
block sums modulo $Q$, since the disjoint blocks give
equal fibre sizes. The unit factors in the lists in
\eqref{eq:crt} preserve these averages.

\subsect{A tree at a small prime}
Expand the local trace over its alternating row and column
indices. Averaging the modulations with zero frequency sum
in each block makes the physical indices in that block
equal by orthogonality. Identify the vertices of the cycle
accordingly. The result is a tree with $k$ edges and
$k+1$ vertices, each edge traversed once in each direction.
Indeed the first deletion removes a singleton and identifies
its two neighbours, which adds a leaf to the smaller tree
when read in reverse. The last pair gives one edge.
Every vertex has degree its block size. Hence the local
average with unit $c'$ is
\begin{equation}\label{eq:treeavg}
  \frac1Q\sum_{(m_C,n_B)}
          \prod_{(C,B)\in E(\pi)}|K_{Q,c'}(m_C,n_B)|^2 ,
\end{equation}
where $E(\pi)$ is the edge set. All column labels must
be units.

Put $\rho_p=1-1/p$. The squared column norms for units
are $\rho_p$. For $e\ge2$ all rows at nonunits vanish by
summing the last digit in the Kloosterman sum. All unit
rows then have squared norm $\rho_p$ by homogeneity.
Summing out leaves one at a time gives $\rho_p^k$
and the last vertex supplies $\rho_p$ after normalization.
Thus \eqref{eq:treeavg} is $\rho_p^{k+1}$.

For $e=1$ the zero row has squared absolute entries $p^{-2}$
in all unit columns. On units the matrix of squared absolute
entries has all row and column sums $h=\rho_p-p^{-2}$.
Fix the set $S\subset A(\pi)$ of row vertices with label zero.
Their incident edges number $d_S=\sum_{C\in S}|C|$.
Deleting them and the vertices in $S$ leaves a forest
with $k-d_S$ edges and $1+d_S-|S|$ components, including
isolated vertices. Leaf summation gives for \eqref{eq:treeavg}
\begin{align*}
 &\frac1p\sum_{S\subset A(\pi)}
         p^{-2d_S}(p-1)^{1+d_S-|S|} h^{k-d_S}\\
 &\hspace{12mm}=\rho_p^{k+1}\prod_{C\in A(\pi)}
          \left[\left(1-\frac1{p(p-1)}\right)^{|C|}
                    +\frac{p^{-|C|}}{p-1}\right].
\end{align*}
Each bracket differs from one by $O_k(p^{-2})$.
Including the omitted brackets at $p>z$ therefore fits
the error in \eqref{eq:arblead}, proving that estimate.

\subsect{Series for rooted plane trees}
First suppose $\rho\to r$ and each fixed indicator
$\ind_{p\parallel q}$ stabilizes, with set $E$ as in the
theorem. The summable bound just given implies
$G_d(q)\to G_d$ for each fixed $d$. Divide
\eqref{eq:arblead} and \eqref{eq:allerr} by
$\beta\alpha^k=q^{-o(1)}$. Since $\gamma_1\gamma_2
=\alpha\beta$ and $i+j=k+1$, the $k$-th moment of $\nu_q$
converges to
\begin{equation}\label{eq:treecoeff}
       r^{k+1}\sum_{\pi\in\mathcal P_k}
                    a^{i-1}b^{j-1}\prod_{C\in A(\pi)}G_{|C|}
\end{equation}
with $0^0=1$.

The partitions are in bijection with rooted plane trees
of $k$ edges, the root a row vertex. Indeed, the traversal
above starts at the first row occurrence and must explore
each branch before crossing back along the edge leading
to it. Thus the children at each vertex are ordered.
Conversely the contour of a rooted plane tree, omitting
the final repeat of the root, recovers the partition by
equal vertices. Any nonroot leaf at more than one edge
gives a singleton whose deletion merges two occurrences
of its parent. Repeating this gives an allowed scheme.

Let $C$ be the series of column-rooted subtrees omitting
the weight of the top vertex and its incoming edge.
Weight each edge by $z$, row and column vertices by
$a,b$ respectively, with an additional factor $G_d$ for
each row vertex of degree $d$. Taking the first child
at a column root gives
\[
 C=1+ C za\sum_{l\ge0}G_{l+1}(zb C)^l,\qquad
 H=\sum_{d\ge1}G_d b^{d-1}(zC)^d .
\]
In $H$ we omit the factor $a$ of the row root and one
factor $b$ at its first child, as in \eqref{eq:treecoeff}.
Thus $C=1+aH$, proving \eqref{eq:trees}, also for $ab=0$.
The coefficients are bounded by the Catalan numbers, hence
by $4^k$. Tightness and convergence follow by moments as
in Section~\ref{sec:limits}, with support in $[0,4r]$.
For $E$ empty the sum after removing $r^{k+1}$ in
\eqref{eq:treecoeff} is the Narayana polynomial. Indeed
the same partition expansion for \eqref{eq:F} at $\rho=1$
uses \eqref{eq:classes} with $D=1$, and \eqref{eq:narayana}
gives its homogeneous part of degree $k+1$.

\subsect{Mass at zero}
Suppose $r>0$. For every finite subset of $E$, its product
of $1-1/p$ is at least $r$. Thus $\nu\ge r>0$ and
$\sum_{p\in E}1/p<\infty$. Write $A_p=1-1/(p(p-1))$.
Choose independently $B_p=A_p$ with probability $1-1/p$
and $B_p=1/p$ with probability $1/p$, and put
$B=\prod_{p\in E}B_p$. This product is positive almost
surely, since only finitely many second choices occur
and $\prod_p A_p>0$. By independence,
$\E B^d=\nu G_d$ for $d\ge1$.

For the limit $\mu$ of $\nu_q$ put
\[
   y(t)=\frac1r\int\frac{tx/r}{1+tx/r}\dd\mu(x)\qquad(t\ge0).
\]
Near zero $y(t)=-H(-t)$. Summing the geometric series in
\eqref{eq:trees} yields
\begin{equation}\label{eq:zeroatom}
       y(t)=\frac1\nu\,\E
              \frac{t(1-a y(t))B}{1+bt(1-a y(t))B}.
\end{equation}
Both sides are real analytic while $1-a y(t)>0$ on the
interval from zero, by boundedness and positivity of the
denominators. A first finite point where $1-a y(t)=0$
would give $y(t)=0$ by continuity, which is impossible.
Hence the identity holds for all $t\ge0$.

For $b=0$ we have $a=1$ and $y(t)=t/(1+t)$.
Otherwise $y$ increases to $y_\infty\le1/(b\nu)$ with
$a y_\infty\le1$. If $a y_\infty<1$ then dominated
convergence in \eqref{eq:zeroatom} gives
$y_\infty=1/(b\nu)$ since $B>0$ almost surely.
If $a y_\infty=1$ then $y_\infty=1/a$.
In all cases $y_\infty=1/\max(a,b\nu)$, giving the
stated mass $1-r y_\infty$ at zero.

\subsect{Recovering the primes}
Every subsequence admits a further subsequence on which
$\rho$ converges and the indicators stabilize by diagonal
extraction. The first moment of its limit is $r^2$.
For $r=0$ or $b=0$ the moments above give the measures
in the theorem, independently of $E$.

For $rb>0$, the limiting moments determine all $G_k$
successively by \eqref{eq:trees}, since $G_k$ enters
$[z^k]H$ with coefficient $b^{k-1}$. To recover $E$ write
\[
 A(E)=\prod_{p\in E}A_p,\qquad c_p=1/(p A_p),\qquad
 G_k=A(E)^k\prod_{p\in E}(1+c_p^k/(p-1)).
\]
The $c_p$ decrease strictly from $c_2=1$ and
$\sum_p c_p/(p-1)<\infty$. Hence $G_k^{1/k}\to A(E)$,
and $G_k/A(E)^k$ tends to two or one according as
$2\in E$ or $2\notin E$. If two such sets with the same
$G_k$ differ, take the least prime $p_0\ge3$ of their
symmetric difference. In the difference of the logarithms
of the remaining products its contribution is
$\pm c_{p_0}^k/(p_0-1)+o(c_{p_0}^k)$. The entire tail is
$o(c_{p_0}^k)$ by dominated convergence. This is impossible.
Thus weak convergence forces all the required parameters
to have the same limits on all extracted subsequences.
The converse follows from the same extraction argument.
This completes the proof of Theorem~\ref{th:classification}.

\section{Deterministic projections in every dimension}\label{sec:extensions}

The matrix $K$ loses rank at small primes. We can complete
the two inversions in another way if we want projections
of prescribed ranks. The change is confined to the nonunits.
A different pole on this part of the domain prevents a
nonzero integer translation from making two poles coincide.

For each prime $p$ take the first of $2,3,6,13,17$ admitting
a square root $\xi$ in $\Z_p^\times$. For $p\ge5$ at least
one of the first three is a square modulo $p$ and lifts.
Use $13$ if necessary at three and $17$ at two. Choose the
root in the lower half of the nonzero residues at odd primes,
and the root congruent to one modulo four at two.
Modulo each $p^e\parallel q$ set
\[
  J(x)=\begin{cases}
           1/x & p\nmid x,\\
           \xi^{-1}+1/(x-\xi)& p\mid x .
       \end{cases}
\]
The second branch maps the multiples of $p$ bijectively
onto themselves, with inverse $y\mapsto\xi+1/(y-\xi^{-1})$.
Combine these permutations by the Chinese remainder theorem.
Write
\begin{equation}\label{eq:completion}
 U_q(m,n)=\frac1q\sum_{x\bmod q}e_q(mx+J(x)J(n)),\qquad
 A_h=M_h,\qquad B_h=U_q M_h U_q^* .
\end{equation}
The matrix $U_q$ is the product of a unitary Fourier matrix
and one with permuted rows and columns. It fixes $\delta_0$.

\begin{thm}\label{th:det}
For each $k\ge1$ there is $c_k>0$ such that a word of length
at most $2k$ with integer parameters of absolute value
at most $H\ge2$, nonempty after reduction in $\Gamma$, satisfies
\begin{equation}\label{eq:det}
        q^{-1}|\Tr w(A,B)|\ll_k q^{-c_k} H^{1/2}.
\end{equation}
For an interval $I_t$ of residues let
\[
 P_t=B_t\operatorname{diag}(\ind_{I_t})B_t^*,\qquad
 D_t=P_t-(|I_t|/q)\,\mathrm{Id}.
\]
There is $\eta_k>0$ such that, uniformly for $0\le t_i\le q^{\eta_k}$
integers and $t_i\ne t_{i+1}$ for $1\le i<k$,
\begin{equation}\label{eq:projections}
                q^{-1}|\Tr D_{t_1}\cdots D_{t_k}|
                              \ll_k q^{-\eta_k}.
\end{equation}
\end{thm}

Thus $A_1,B_1$ converge in joint moments to two free Haar
unitaries. Any fixed number of the projections with distinct
fixed indices are asymptotically free if their normalized
ranks have limits, since centering a polynomial in a projection
leaves a multiple of the centered projection. There is a
simple obstruction to strong convergence. When two intervals
contain zero the projections have a common fixed vector,
even when both normalized ranks tend to zero. The statement
about projections uses intervals, without independent changes
of the steps.

\begin{proof}
We first deduce \eqref{eq:projections} from \eqref{eq:det}.
Use the Fej\'er approximation of Section~\ref{sec:content}
of order $R=\lfloor q^\gamma\rfloor<q$. The constant
coefficient is the normalized rank, so the centered product
gives words
\[
                   \prod_{i=1}^k B_{t_i} A_{h_i} B_{-t_i},
                          \qquad 0<|h_i|<R .
\]
They are nonempty since all intermediate differences are
nonzero, and have length at most $2k+1$ after merging.
Take $0<\gamma<\min(c_{k+1},1/2)$ and
$0<\eta_k<\min(\gamma,c_{k+1}-\gamma/2)$.
The Fourier cost $O_k((\log(2R))^k)$ and the approximation
error $O_k(\log(2R)/R+1/q)$ give the result.

\subsect{On one choice of branches}
For \eqref{eq:det} reduce the word cyclically over the
integers. A single letter of parameter $l\ne0$ has trace
zero unless $q\mid l$, when $q\le 2kH$ suffices for the
claim with $c_k\le1/2$. Otherwise rotate to $r\le k$ pairs
$(\lambda_i,\mu_i)$ of nonzero integers of sizes at most
$2kH$. Each local trace at $Q=p^e\parallel q$ has the form
\[
 Q^{-r}\sum_{x,n\bmod Q}e_Q\!\left(u\sum_i
      \left\{\mu_i n_i+
      J(n_i)\big(J(x_i-\lambda_i)-J(x_{i+1})\big)\right\}\right),
\]
where $u=(q/Q)^{-1}\bmod Q$. This follows as in
\eqref{eq:stationary}, with the same $u$ on every phase.
For $e=1$ the rank comparison in Section~\ref{sec:words}
and Proposition~\ref{prop:local} give a normalized bound
$O_k(p^{-1/2})$ unless $p\mid\prod_i\lambda_i\mu_i$.

For $e\ge2$ fix the branches of $J(z)=1/(z-\tau)+\tau'$
at the $3r$ arguments, with $(\tau,\tau')$ either $(0,0)$
or $(\xi,\xi^{-1})$. Denote them respectively by
$(C_i,C'_i)$ at $x_i$, $(c_i,c'_i)$ at $x_i-\lambda_i$
and $(d_i,d'_i)$ at $n_i$. The stationary equations are
\begin{equation}\label{eq:branched}
   y_i=\frac{J(n_{i-1})}{(x_i-C_i)^2}
       =\frac{J(n_i)}{(x_i-\lambda_i-c_i)^2},\qquad
   J(x_{i+1})=J(x_i-\lambda_i)-\mu_i(n_i-d_i)^2 .
\end{equation}
From $x_i,y_i$ we find $J(n_i),n_i,J(x_{i+1}),x_{i+1}$
and $y_{i+1}$ by rational operations with unit denominators
on every solution. The digit argument of \eqref{eq:digits}
applies, since the branches are fixed modulo $p$ and the
derivatives of all branch maps are units.

\subsect{The two poles cannot coincide}
Work in characteristic zero and lift one step by
$y_i=u_i^2$, $v_{i-1}=u_i(x_i-C_i)$. Then
\begin{align*}
 v_i&=v_{i-1}+a_i u_i,\qquad a_i=C_i-\lambda_i-c_i,\\
 u_{i+1}&=u_i+(c'_i-C'_{i+1})v_i-\frac{\mu_i v_i}{(v_i^2-d'_i)^2}.
\end{align*}
Indeed $J(n_i)=v_i^2$ and $u_{i+1}=v_i/(x_{i+1}-C_{i+1})$.
The two changes are birational and commute with simultaneous
negation. They hold on a dense open with all denominators
nonzero. Since $\xi$ is irrational, $a_i\ne0$ even for two
different branches.

If the composition on $x_1,y_1$ were the identity, the lift
would return up to sign on a dense open. On any curve of such
returns there, eliminate $u_i$ to get, with the boundary signs
as in Lemma~\ref{lem:height},
\[
   \frac{\mu_i v_i}{(v_i^2-d'_i)^2}
    =(c'_i-C'_{i+1})v_i+\frac{v_i-v_{i-1}}{a_i}
                   -\frac{v_{i+1}-v_i}{a_{i+1}} .
\]
Write $h(v)$ for the degree of the pole divisor on the smooth
projective model. The poles on the left have total degree
$3h(v_i)$ if $d'_i=0$ and $4h(v_i)$ otherwise. All lie
over finite values of $v_i$, where the linear term in $v_i$
is regular. Thus $3h(v_i)\le h(v_{i-1})+h(v_{i+1})$.
Summing forces all the $v_i$, then the $u_i$, to be constant.
This excludes the identity.

\subsect{A common integer}
For each of the five choices of $\xi^2$ and every branch
list take the two numerators of the differences of final
and initial coordinates in \eqref{eq:branched}, without
cancelling. Clear the algebraic coefficients by a power
of $\xi^2$, a unit at the prime where this list is used.
Choose a nonzero coefficient from either numerator. Multiply
the absolute field norms of the chosen algebraic integers,
over all lists and fields, by $\prod_i|\lambda_i\mu_i|$
to obtain an integer $B$. For some $D=D(k)$ we have
$1\le B\le H^D$ and the degrees are at most $D$, by
counting operations in both embeddings. For each prime
the chosen coefficient has valuation at most $v_p(B)$
since its conjugate is integral.

Section~\ref{sec:content} now gives a bound
$O_k(p^{2m-(m-v_p(B))_+/(2D)})$ for the number of stationary
points modulo $p^m$ over all branch lists. Thus the
normalized local bound is $O_k(p^{-(e-3v_p(B))_+/(6D)})$
also for this completion. For $e=1$ use the estimate above
or contraction. Multiplication gives
$O_k(C_k^{\omega(q)}q^{-1/(6D)}H^{1/2})$, proving
\eqref{eq:det} with $c_k=1/(12D)$.
\end{proof}

\section{Dilation near zero}\label{sec:norm}

We prove Theorem~\ref{th:norm} by the dilation argument of
\cite[Section~2.5]{Huixi}, using the moment bound at given
positions. After changing $c$ we may omit the two unit
multipliers. Contraction gives the first term. The second
follows by Hilbert--Schmidt from
$|S_q(z)|\le q^{1/2+o(1)}$ uniformly in $z$ for cubefree $q$.
At a prime use the Weil bound, also immediate from
\cite[4.1.1]{KatzG} for $z$ a unit. At $p^2$ summing over
the last digit leaves only $x^2=z\bmod p$, giving at most
$2p$. Multiply by the Chinese remainder theorem.

For the third term set
\[
           R_0=\left(\frac{q^k}{M^kN}\right)^{1/(k+1)} .
\]
If $R_0<100$ contraction suffices. Otherwise $M<q$ and
$R_0M/q=(M/(qN))^{1/(k+1)}\le1$. Take $R=\lfloor R_0/10\rfloor$.
For unit vectors $u,v$ on the two supports we may assume
that $v$ is supported on units, since other columns vanish.
For $l\le R$ coprime to $q$, let $u_l,v_l$ be their dilates
by $l$. The pairing is unchanged. With $P$ the restriction
to the intervals enlarged by the factor $R$ we have
\[
       |\langle u,Kv\rangle|^{2k}\le\norm{Pv_l}^{2k}
          \le\langle v_l,(P^*P)^k v_l\rangle
\]
by convexity. A point $z$ in the support of $v_l$ has
$z=ln\ne0$ as an equality of least absolute integer
representatives, since $RM\le q/10$. Thus only $q^{o(1)}$
such $l$ occur per point by the divisor bound. Cauchy's
inequality on each support gives
$\sum_l|\langle v_l,w\rangle|^2\le q^{o(1)}\norm{w}^2$.
Summing on an eigenbasis and using
Theorem~\ref{th:uniform} gives
\[
 \#\{l\le R:(l,q)=1\}|\langle u,Kv\rangle|^{2k}
   \le q^{o(1)}\Tr((P^*P)^k)
   \ll_k q^{o(1)}\big(1+R^{k+1}M^kN/q^k\big).
\]
The count is at least $R q^{-o(1)}$ by inclusion-exclusion
if $R$ exceeds a fixed small power of $q$, and by $l=1$
below that threshold, taking the power arbitrarily small.
This proves \eqref{eq:norm}.

For $M=q^{1-\eta}$, $N=q^{1-\nu}$, $\eta\le\nu$, the
third term saves the exponent
\[
              \frac{k\eta+\nu-1}{2k(k+1)}.
\]
The difference from the saving at $k+1$ has the sign of
$k\eta-2(1-\nu)$. In particular for equal lengths $k$
is optimal among these terms if
$2/(k+2)\le\eta\le2/(k+1)$.

\subsect{Removing powers of exponent at least three}
For arbitrary $q$ put $q_3=\prod_{p^e\parallel q,\ e\ge3}p^e$.
Enlarge the supports to their projections modulo $q/q_3$
times all residues modulo $q_3$. By the tensor decomposition
in \eqref{eq:crt} and contraction on the second factor,
\begin{equation}\label{eq:cubes}
  \norm{K_{I,J}}\ll_k q^{o(1)}q_3^b
     \left(\frac{M^k N}{q^k}\right)^{1/(2k(k+1))},
        \qquad b=\frac1{2(k+1)} .
\end{equation}
This holds also for $q/q_3=1$ by contraction. For $b<2/3$,
\begin{equation}\label{eq:cubesum}
                  \sum_{q\le T}q_3^b/q\ll_b1+\log T.
\end{equation}
Indeed, for numbers whose positive prime exponents are
all at least three, the Dirichlet series converges absolutely
at $1-b>1/3$. The other factor costs at most the harmonic sum.

\section{Completing two intervals}\label{sec:products}

\begin{proof}[Proof of Theorem~\ref{th:products}]
We may increase $\omega$ to at least $1/2$ while keeping
$\omega<\Omega_k(y)$. We first consider a common rectangle,
and by duality insert any complex coefficients $\beta_u$
with $\sum|\beta_u|^2\le Y$. We prove a bound
\begin{equation}\label{eq:rectangle}
                     \ll q_3^b X^{1-\xi_0}/q
\end{equation}
for the weighted discrepancy, with $\xi_0>0$ depending
only on $k,y,\omega$ and $b$ as in \eqref{eq:cubes}.
We omit $q=1$ and nonunit $u$, which give zero discrepancy.

\subsect{Finite completion}
We give the calculation to track the support needed for the
norm bound. Compare \cite[Sections~17--18]{Quotients},
\cite{Cycles} and \cite[Section~2.6]{Huixi}. Subtracting
the coprime term is subtracting the average over the unit
classes $a$. Complete both intervals by Fourier inversion
modulo $q$, taking $-q/2<h,j\le q/2$. The terms with
$hj=0$ are independent of $a$ and cancel. For the others
use Selberg's identity \cite[(1.1)]{XiS}
\[
    \sum_{v\in\U_q}e_q(hv+ja/(uv))
       =\sum_{d\mid(h,j,q)}d S_{q/d}\left(\frac{a(h/d)(j/d)}u\right).
\]
Fix $d$ and put $r=q/d$, $h=dh'$, $j=dj'$, so $r\ge2$.
The interval sums at these frequencies, divided by $A,B$,
are $O(\min(1,r/(A|h'|)))$ and $O(\min(1,r/(B|j'|)))$
by geometric summation. These bounds hold also for intervals
longer than $q$.

On dyadic pieces $H_1\le|h'|<2H_1$, $H_2\le|j'|<2H_2$
with $H_i\ge1$, set
\[
 P_0=\max(1,AH_1/r)\max(1,BH_2/r),\qquad
 Z=r^2/(AB)=r^2Y/X,\qquad L=H_1H_2\le P_0 Z .
\]
Group by $z=h'j'$ first as an integer, obtaining a coefficient
$O(X^{o(1)}/P_0)$ by the divisor bound. Grouping further
modulo $r$ the Euclidean norm is
\[
 \ll X^{o(1)}\frac{\sqrt L}{P_0}\sqrt{1+L/r}
   \ll X^{o(1)}\frac r{\sqrt{AB}}
                    \big(P_0^{-1/2}+\sqrt{r/(AB)}\big).
\]
The norm of the coefficients in $u$ grouped modulo $r$ is
$\ll\sqrt{Y(1+Y/r)}$ by Cauchy's inequality. The prefactor
of the bilinear form with matrix $K_{r,a}$ is
$ABdr/q^2=AB/q$. Denote the norm of the restriction by
$G$ with first support in $[-4P_0 Z,4P_0 Z]$ and second
in $[1,Y]$ modulo $r$. After division by $X/q$ the bound
for this piece is
\begin{equation}\label{eq:piece}
 \ll X^{o(1)}\frac r{\sqrt X}\sqrt{1+Y/r}
                   \big(P_0^{-1/2}+\sqrt{r/(AB)}\big)G .
\end{equation}
Apply the same estimate separately to the average in $a$.

\subsect{Choosing the moment order}
If $r<Y$, use contraction, since $r\sqrt{1+Y/r}\ll Y$
and $r/(AB)<Y^2/X$. For $r\ge Y$ the second term in
parentheses with contraction gives
$O(X^{(3\omega+y-2)/2+o(1)})$.
This saves a power since
\[
          2-3\Omega_k(y)-y=\frac{k^2(1-2y)+3y}{k(2k+3)}>0 .
\]
For the first term $\max(P_0 Z,Y)^k\min(P_0 Z,Y)$ is at
most $P_0^k\max(Z,Y)^k\min(Z,Y)$, also if $Z<1$.
Use $P_0 Z\ge1$, $r_3\le q_3$ and \eqref{eq:cubes} to obtain
\[
     G\ll X^{o(1)}q_3^b P_0^b
            \left(\frac{\max(Z,Y)^k\min(Z,Y)}{r^k}
                                      \right)^{1/(2k(k+1))}.
\]
Absorb $P_0^b$ in $P_0^{-1/2}$. The expression with $r/\sqrt X$
is increasing in $r$ on either side of $\sqrt X$.
Below it the exponent of $r$ is $1+(2-k)/(2k(k+1))>0$.
Above it $Z\ge Y$ and
\begin{align*}
 \frac r{\sqrt X}
      \left(\frac{r^kY^{k+1}}{X^k}\right)^{1/(2k(k+1))}
    &\le X^{\omega-1/2+(\omega-1)/(2(k+1))+y/(2k)}\\
    &=X^{-(2k+3)(\Omega_k(y)-\omega)/(2(k+1))}.
\end{align*}
All divisor and dyadic losses are $X^{o(1)}$.
This proves \eqref{eq:rectangle}, with $\xi_0$ any positive
number strictly below the minimum of the three savings.

\subsect{Domains depending on the third variable}
Choose $W\asymp X^{\xi_0/3}$ integral. Subdivide each initial
interval into at most $W$ consecutive intervals of nearly
equal cardinality, using singletons if there are fewer
than $W$ points. Take nonnegative $\lambda_u$ with
$\sum\lambda_u^2\le Y$, and for each $u$ choose a domain
attaining its maximum. For each cell, use \eqref{eq:rectangle}
with signs and with coefficients zero outside any desired
subset of $u$'s. This bounds the weighted absolute cell
discrepancies. For a partially covered cell we may bound
the discrepancy of the selected points by the absolute
discrepancy on the whole cell plus twice the reference
count on the whole cell, by positivity.

The partial cells for any one $u$ contain in total
$O(AB/W)$ points. If both sides have at least $W$ points,
the monotone boundary including its jumps and the sides
of the rectangle meet $O(W)$ cells. If one side is shorter,
on each singleton of that side the section is an interval
and has at most two partial cells. If both are shorter
there are none. Using $\sum\lambda_u\ll Y$ and duality,
we have proved
\[
       E(q)\ll q_3^b X^{1+o(1)}q^{-1}
                      (W^2 X^{-\xi_0}+W^{-1}).
\]
The argument permits fixed constant factors in all
lengths. Sum by \eqref{eq:cubesum} to obtain
\eqref{eq:products}.
\end{proof}

\section{Two families of triples of primes}\label{sec:triples}

\subsect{Input on products of rough numbers}
In this section and the next, take $a,\delta,\eps,x$ as in
Theorem~\ref{th:triples}. Write $F\simeq G$ for the
conclusion of \eqref{eq:triples} with $F-G$ as argument
of $D_q$. This compares discrepancies, even when the
supports are disjoint. Set
\[
  \alpha_*=\tfrac16-\tfrac43\delta,\qquad
  \rho_*=\tfrac35-\tfrac25\delta,\qquad
  H(n)=\ind_{n>1}\ind_{P^-(n)>x^{\alpha_*}}.
\]
Use exponents $t_i=\log_x n_i$ for factors of $n$ and
$\Sigma=\sum_i t_i$. A subset is central if its sum and
the complementary sum both lie in $[1/2-\delta,1/2+\delta]$.
In particular its sum lies in
$[\Sigma-1/2-\delta,1/2+\delta]$ since $\Sigma\ge1$.

We use \cite[Proposition~12.1]{Levels}, based in turn on
\cite[Sections~6--8]{Profiles}. For products of at most
six factors counted by $H$, the part outside the following
four regions is $\simeq0$. The input holds up to $1/106$
in place of $1/386$, with the same formulas for
$\alpha_*,\rho_*$. Order the exponents decreasingly.
Use $N_c,N_m,N_5,N_6$ for the respective counts of
unordered factorizations.
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
Count & Factors & Conditions\\
\midrule
$N_c$ & 4 & Every pair is central.\\
$N_m$ & 4 & $t_1+t_2>\rho_*$ and every pair crossing
$\{1,2\}\mid\{3,4\}$ is central.\\
$N_5$ & 5 & Each pair containing the largest factor is central.\\
$N_6$ & 6 & Every triple is central.\\
\bottomrule
\end{tabular}
\end{center}
A fixed number of further linear comparisons on the
exponents, with fixed coefficients and variable thresholds,
is allowed. One may work with squarefree $n$ throughout.
Indeed, integers divisible by $p^2$ for some $p>x^{\alpha_*}$
number $O(x^{1-\alpha_*})$, and for each the sum of costs
is bounded by a fixed divisor weight times
$\tau(|n-a|)+\sum_{q\le x}1/\ph(q)=x^{o(1)}$, with $\tau$
the divisor function. Thus order can be imposed by extra
cuts. A common subinterval is handled by subtraction at
its two endpoints.

\subsect{The mixed region}
We claim that $N_m\simeq0$ with the same extra cuts.
We include the parameter choices because this step fixes
the exponent in Theorem~\ref{th:triples}. The analogous
step in \cite[Section~11]{QuotientLaw} uses
\cite[Theorem~1.1]{Huixi}. Here we use
Theorem~\ref{th:products}.

Take $L=\log x$. Subdivide the dyads for the four factors
into boxes of ratio $1+L^{-D}$ for a sufficiently large
fixed $D$. For any comparison, fixing the other coordinates
restricts one variable with nonzero coefficient in a boundary
box to relative length $O(L^{-D})$. All scales are bounded
below by fixed powers of $x$. Thus $O(xL^{-D+O(1)})$ tuples
are lost. For $T$ such tuples the cost is
$O(\sqrt{xT}L^{O(1)})$ by Cauchy's inequality and divisor
moments as in \cite[(6.4)]{Profiles}. This allows arbitrarily
large logarithmic savings including for strict comparisons.
There are only $L^{O_D(1)}$ remaining boxes.

On each of these use the lowering of the sifting limit in
\cite[Section~6, fixed range]{Profiles} on the two largest
coordinates, having dropped the squarefree restriction.
Specifically one may replace $H$ there by
$\ind_{P^-\ge z_0}$, $z_0=\exp(L/(\log L)^3)$, at negligible
discrepancy. The proof in that section handles the small
moduli before replacement and, in each change, isolates
the least prime in $[z_0,x^{\alpha_*}]$ and combines all
remaining variables into a divisor-bounded coefficient.
We are in its fixed range since $\delta\le1/386<1/106$,
with exactly its sifting exponent and a fixed margin
$\eps$ on the moduli. All thresholds are separated by the
box subdivision.

Expand each remaining low sieve by inclusion-exclusion,
keeping divisors $d_i\le x^\kappa$ for $i=1,2$, where
$\kappa>0$ is fixed sufficiently small after $\eps$.
For squarefree $d>x^\kappa$ with all prime factors below
$z_0$ the sum of $1/d$ is at most
\[
 e^{-\kappa(\log L)^3}
           \prod_{p<z_0}(1+p^{-1+1/\log z_0})
                         \ll e^{-\kappa(\log L)^3}L^{O(1)}.
\]
This handles discarded tuples by the same divisor moment
bound, as in \cite[Lemma~7.1]{Profiles}. In the retained
terms the other two factors give one coefficient sequence
bounded by the divisor function of their product. Its
length is $\ll x^{y_0}$, $y_0=1-\rho_*=2/5+2\delta/5$.
Use the containing dyadic scales of the two larger variables,
divided by $d_1,d_2$, for the two intervals. The product
of the three scales is $X'\asymp x/(d_1d_2)$.

We have
\begin{equation}\label{eq:k9}
 \Omega_9(y_0)-\tfrac12-\delta
      =\frac{9-20y_0}{378}-\delta
      =\frac{1-386\delta}{378}\ge0 .
\end{equation}
By continuity take $\xi>0$ and then $\kappa>0$ so small
that $x^{y_0}\ll(X')^{y_0+\xi}$ and
$x^{1/2+\delta-\eps}\le(X')^{\Omega_9(y_0+\xi)-\xi}$.
We may also impose $y_0+\xi<1/2$ and $\kappa<\alpha_*/2$.
If $(q,d_1d_2)>1$ both counts vanish. Otherwise the maximum
over classes in Theorem~\ref{th:products} allows the class
$a/(d_1d_2)$. The power saving at $X'$ absorbs $x^{o(1)}$
in the coefficient norm, the reciprocal divisor sums and the
boxes. This proves the claim. In \eqref{eq:omega} the threshold
on $\delta$ for $k\ge5$ is $(k-4)/(20k^2+34k+4)$.
It is largest at $k=9$, since the numerator in the
comparison with $1/386$ is $4(k-9)(5k-43)$.

\subsect{The three rows}
In $N_c$, $|t_i-1/4|\le3\delta/2$, by adding the three
central pairs through $i$ to get $\Sigma+2t_i$.
In $N_5$ write the largest exponent as $u$ and the others
as $s_i$. Adding the four pairs through $u$ gives
$\Sigma+3u$, so $|u-1/3|\le4\delta/3$. The $s_i$ differ
pairwise by at most $2\delta$, and any three have central
sum. Each is within $4\delta/3$ of the mean of such a
triple, so $|s_i-1/6|\le5\delta/3$. The last bound holds
throughout $N_6$ by comparing triples with two common
indices. In particular $N_c$ and $N_6$ consist of primes,
as do the four smaller factors in $N_5$, since the
exponents in question are below $2\alpha_*$.

Let $v,w$ be the two pair sums in any partition of the
four smaller exponents of $N_5$. Then
\begin{equation}\label{eq:gaps}
               |u-w|=|2u+v-\Sigma|\le 2\delta,\qquad
               |u-v|\le2\delta .
\end{equation}
Indeed, $2u+v$ is a sum of two central sums and lies between
$2\Sigma-1-2\delta$ and $1+2\delta$. This proves the first
bound, and exchange gives the second. Thus the two
\emph{consecutive} gaps of the sorted triple are at most
$2\delta$ regardless of the rank of $u$.

\subsect{Applying the convolution logarithm}
Since $7\alpha_*>1$, on $n\le2x$ the convolution logarithm
of $\ind_{\{1\}}+H$ is
$\sum_{j=1}^6(-1)^{j-1}H^{*j}/j$ for $x$ sufficiently large,
where $*$ denotes Dirichlet convolution. Its Euler product
description gives weight $1/j$ to $p^j$ with $p>x^{\alpha_*}$
and zero elsewhere. Insert this identity on each required
prime, keeping the size cuts. All the prime exponents in
\eqref{eq:T} exceed $\alpha_*$ for large $x$, since
$\Sigma=1+O(1/L)$. We may ignore multiples of the large
squares as above. On a group of $j$ unordered factors
the coefficient is $(-1)^{j-1}(j-1)!$ by counting orders
\cite[Lemma~3.1]{Transfers}. Summing over groupings, we obtain
\begin{equation}\label{eq:table}
 \begin{aligned}
 P&\simeq-6N_c+24N_5-120N_6,\\
 T_4&\simeq-6N_c,\qquad T_3\simeq3N_5-15N_6 .
 \end{aligned}
\end{equation}
For $T_4$ in $N_c$ all six choices of a pair give the
largest group, of central size. The difference of the
two remaining exponents is a difference of central sums,
hence at most $2\delta$ in absolute value. No group in
$N_c$ is near a third. In $N_5,N_6$ none is near a quarter.
More precisely, the two smaller exponents in $T_4$ are
within $3\delta/2+O(1/L)$ of $1/4$, and all three in $T_3$
are within $2\delta+O(1/L)$ of $1/3$. The bounds above
and $\delta\le1/386$ therefore exclude other group sizes.
For $T_3$ in $N_5$ use the three partitions in
\eqref{eq:gaps}. In $N_6$ merging any pair first gives
$N_5$, since the triples were central. Thus all fifteen
partitions into three pairs contribute. The signs in
\eqref{eq:table} come from the number of pair groups.
This proves Theorem~\ref{th:triples}.

\section{Positive corrections of both signs}\label{sec:weights}

The mass of $T_4+8T_3$, relative to the primes, is
$352\delta^2+O(\delta^4)$ as we will see below. To make
a lower bound on prime counts we want a lighter nonnegative
weight equivalent to $P$. For an upper bound we need a
nonnegative weight equivalent to $-P$. Throughout this
section all counts used in the two final corrections are
on products of distinct primes.

\subsect{Two quarters in a triple}
In $T_4$ require also $|v+w-1/2|\le\delta$.
For the two smaller exponents $t_i,t_j$ of a triple put
\[
  z=2(t_i-\Sigma/4)/\delta,\qquad z'=2(t_j-\Sigma/4)/\delta.
\]
Then $|z+z'|\le2$, $|z-z'|\le4$. Set
\begin{equation}\label{eq:f}
 f(z,z')=1+\tfrac3{16}\big\{(z+3z')\operatorname{sgn}z
                      +(z'+3z)\operatorname{sgn}z'\big\},
\end{equation}
taking the sign of zero to be zero. In $N_c$, with
$z_i=2(t_i-\Sigma/4)/\delta$, we have
\begin{equation}\label{eq:six}
            \sum_{i<j} f(z_i,z_j)=6 .
\end{equation}
Indeed the coefficient of $\operatorname{sgn}z_i$
is proportional to $3z_i+3\sum_{j\ne i}z_j=0$.
This leaves freedom to reduce the average cost on triples.

The weight can be negative. Use $f_+=\max(f,0)$ in the
restricted triple count, denoted by $T_4^*$. On each
factorization in $N_c$ let $H_4$ be the sum of the six
values of $f_-=\max(-f,0)$. Write $H_4N_c$ for the sum
of $H_4$ over these factorizations, and use the same
convention for later weights. All choices of singletons
in $N_c$ meet the extra cut. Thus
\[
                       T_4^*\simeq-(6+H_4)N_c .
\]
The cost of restoring the negative part falls on four
primes, of lower total mass than the triples. These
piecewise affine weights are permitted in
Section~\ref{sec:triples}. Split by the linear inequalities,
then integrate half-line indicators for each normalized
linear form over its bounded range. This argument uses
uniformity in the thresholds, also when the width varies.

\subsect{The lower bound for primes}
Let $W_5$ be $N_5$ restricted to five prime factors.
Using the logarithm on its five arguments gives
\begin{equation}\label{eq:W5}
                  W_5\simeq N_5-15N_6 .
\end{equation}
All fifteen choices of a pair in $N_6$ are admissible.
Hence the nonnegative weight
\begin{equation}\label{eq:minus}
       M_-=T_4^*+H_4N_c+24W_5+240N_6
\end{equation}
satisfies $M_-\simeq P$ by \eqref{eq:table}.

\subsect{Merging two sixths}
For the other sign, take four primes with two exponents
$u_1,u_2$ within $2\delta$ of $\Sigma/3$ and two
$s_1,s_2$ within $2\delta$ of $\Sigma/6$, all $>\alpha_*$.
Require all four crossing pairs to be central, and
\[
                  |u_i-s_1-s_2|\le2\delta\qquad (i=1,2).
\]
Call the resulting indicator $R_0$. Write the large and
small exponents in decreasing order within each pair as
\begin{equation}\label{eq:vrt}
          u_1,u_2=\Sigma/3+v\pm r,\qquad
          s_1,s_2=\Sigma/6-v\pm t,\qquad r,t\ge0.
\end{equation}
The crossing conditions give $r+t\le\delta$, and the extra
conditions give $3|v|\le2\delta-r$. These imply both width
bounds even for $\Sigma>1$. Give the configuration weight
\begin{equation}\label{eq:pairweight}
          W(t/\delta),\qquad W(z)=\tfrac{16}3+\tfrac23(4z-1)_+ .
\end{equation}
We write $W R_0$ for this weighted count.

In the logarithmic expansion the term with four rough factors
is negligible by the mixed region estimate, as $u_1+u_2>\rho_*$.
In $N_5$ the only way to satisfy the size conditions is to
merge a pair of the four smaller factors. Indeed the largest
exponent $u$ cannot be grouped with another to give a third,
and $2\alpha_*$ exceeds the allowed small exponents while
$3\alpha_*$ exceeds the large ones. The crossing pairs are
central directly or by taking complements. The original $u$
meets its extra condition by \eqref{eq:gaps}. Thus the
merger is allowed just when the two complementary pair sums
among the four small exponents differ by at most $2\delta$.

Let $B$ be the sum of the weights \eqref{eq:pairweight}
over these allowed mergers in $N_5$, calculated on the
two remaining small exponents each time. In $N_6$ there are
45 partitions into two pairs and two singletons. All qualify,
since one may pass through $N_5$ with either pair as its
largest exponent. Write $C$ for the sum of the weights over
these partitions. We claim
\begin{equation}\label{eq:BC}
               24\le B\le44,\qquad 240\le C\le330 .
\end{equation}
Since $16/3\le W\le22/3$, only the lower bound on $B$
needs proof. Write $s_1\ge s_2\ge s_3\ge s_4$ for the four
small exponents of $N_5$. They have diameter at most
$2\delta$. Both crossed partitions $13|24$ and $14|23$
have pair sums differing by at most the diameter.
If $12|34$ qualifies, all six choices contribute.
Otherwise $s_1+s_2-s_3-s_4>2\delta$, so the four arguments
of $W$ from the crossed choices have sum
$(s_1+s_2-s_3-s_4)/\delta>2$. Convexity, monotonicity and
$W(1/2)=6$ prove the claim.

The two logarithmic expansions are now
\begin{equation}\label{eq:mergers}
 \begin{aligned}
 W R_0&\simeq-B N_5+C N_6,\\
 (B-24)W_5&\simeq (B-24)N_5-(2C-360)N_6 .
 \end{aligned}
\end{equation}
For the second, each of the fifteen mergers from $N_6$
is followed by a merger among the remaining four singletons.
Each final partition has two preimages with the same weight.
All the comparisons defining $B,C$ are linear.
Consequently
\begin{equation}\label{eq:plus}
       M_+=6N_c+W R_0+(B-24)W_5+(C-240)N_6\simeq-P .
\end{equation}
Indeed its image is $6N_c-24N_5+120N_6$.
This proves $P+M_+\simeq0$ and $P-M_-\simeq0$ with
both corrections nonnegative.

\section{Masses and a numerical interval}\label{sec:estimates}

On $x<n\le2x$ normalize a mass by dividing by $x/\log x$.
Denote the limiting masses of $M_+$ and $M_-$ by $U,V$,
respectively. We show that
\begin{equation}\label{eq:masses}
 \begin{aligned}
      U(\delta)&=\tfrac{110495}{48}\delta^3+O(\delta^4),\\
      V(\delta)&=\tfrac{124}{3}\delta^2+\tfrac{128}{27}\delta^3+O(\delta^4)
 \end{aligned}
\end{equation}
and give rational bounds valid throughout the range.
The asymptotic expansions alone would not justify an
interval with specified numerical endpoints.

\subsect{Prime densities}
For $j$ ordered primes of exponents bounded away from zero,
the limiting measure is
\begin{equation}\label{eq:density}
      \frac{\dd t_1\cdots\dd t_{j-1}}{t_1\cdots t_j},
                    \qquad t_j=1-\sum_{i<j}t_i .
\end{equation}
Here and below use the relevant ordering chamber, or divide
by the number of orders when the region includes all of them.
Indeed apply the prime number theorem in the last dyad
after fixing the other primes, then the convergence of their
reciprocal sums to $\dd t_i/t_i$ on compact exponent
intervals. Each size condition changes across the last
dyad only within $O(1/\log x)$ of its boundary. These
strips have limiting measure zero by first taking strips
of fixed width and then sending their width to zero.
The same reasoning applies to bounded piecewise continuous
weights with the indicated hyperplane boundaries
\cite[Section~12]{Profiles}.

For $T_4$ take coordinates $u-1/2,v-w$ on the chamber
and for $T_3$ take $u-v,v-w$. The two rectangles have
area $4\delta^2$ and the inverse Jacobians are $1/2,1/3$
respectively. The densities are $32,27$ at the centres
of the quarter and third configurations. The linear terms
integrate to zero by symmetry in $u-1/2$ in the first
case and vanish on the hyperplane of fixed sum in the
second. Thus the respective masses are
$64\delta^2+O(\delta^4)$ and $36\delta^2+O(\delta^4)$.

\subsect{The weighted triple}
For $T_4^*$ put $s=(z+z')/2$, $d=(z-z')/2$. Allow both
orders of the small exponents, now $1/4+\delta(s\pm d)/2$,
and divide by two. The domain is $|s|\le1$, $|d|\le2$.
The function
is even in each coordinate. On the first quadrant \eqref{eq:f}
is $1+3s/2$ for $d<s$ and $1-3d/4$ for $d>s$. Hence the
mean of $f_+$ is
\[
           \frac12\int_0^1\left[s(1+3s/2)
                   +\int_s^{4/3}(1-3d/4)\dd d\right]\dd s
                           =\frac{31}{48}.
\]
Central symmetry kills the linear term in the density.
Therefore the mass is $\tfrac{124}{3}\delta^2+O(\delta^4)$.

\subsect{Four primes}
For $N_c$ the three quantities $t_i+t_j-1/2$ for
$1\le i<j\le3$ fill $[-\delta,\delta]^3$ with absolute
Jacobian two. The other pairs are complementary.
Divide by $4!$, multiply by six and use density
$4^4+O(\delta^2)$ to get
$256\delta^3+O(\delta^5)$ for $6N_c$.
For the pair $1,2$ the variable $d=(t_1-t_2)/\delta$
is the difference of two of the three scaled coordinates.
We have $f_-=(3|d|/4-1)_+$ since $|s|\le1$. For the
uniform measure on the scaled cube its mean is
\[
                  \frac12\int_{4/3}^2(3d/4-1)(2-d)\dd d
                          =\frac1{54}.
\]
This gives the cubic term $256\delta^3/54$ for $H_4N_c$.

For $R_0$ divide $v,r,t$ in \eqref{eq:vrt} by $\delta$,
using the same letters. We have $r,t\ge0$, $r+t\le1$,
$|v|\le(2-r)/3$ and $v+t<4/3$ by the threshold on the
small primes. The absolute Jacobian is $2\delta^3$, with
density $324+O(\delta)$. The volume and the integral of
$(t-1/4)_+$ on this region are respectively
\begin{equation}\label{eq:volumes}
\begin{aligned}
 V_0&=\int_0^1\left\{\frac{4-2r}{3}(1-r)
             -\frac{(1-4r)_+^2}{18}\right\}\dd r
                =\frac{119}{216},\\
 I_0&=\int_0^{3/4}\frac{4-2r}{3}\frac{(3/4-r)^2}2\dd r\\
    &\hspace{7mm}-\int_0^{1/4}\int_{(2+r)/3}^{1-r}
        (t-1/4)\left(t-\frac{2+r}{3}\right)\dd t\dd r
            =\frac{6815}{82944}.
\end{aligned}
\end{equation}
The subtractions remove the part above $4/3-t$.
The remaining terms on five and six primes have masses
$O(\delta^4)$ and $O(\delta^5)$ respectively, by the
widths of the individual exponents. This gives
\eqref{eq:masses}, since $256+648(16 V_0+8 I_0)/3=110495/48$.

\subsect{Rational bounds}
With $h=1/2$ and $d=\delta$, put
\begin{align*}
 C_3&=\frac{(31/48)8d^2}{(h+d)((h-d)^2-4d^2)},\qquad
 C_4=\frac{d^3}{(1/16-9d^2/4)^2},\\
 C_m&=\frac{2(16 V_0+8 I_0)d^3/3}
              {((1/3+d)^2-d^2)((1/6-d)^2-d^2)},\\
 C_5&=\frac{(2d)^4}{72(1/3-4d/3)\alpha_*^4},\qquad
 C_6=\frac{(3d)^5}{720\alpha_*^6}.
\end{align*}
Then
\begin{equation}\label{eq:rational}
        V\le C_3+C_4/54+24C_5+240C_6,\qquad
        U\le C_4+C_m+20C_5+90C_6 .
\end{equation}
For $C_3$ the product of the three exponents is at least
$u((1-u)^2-4d^2)/4$, decreasing on $[h-d,h+d]$.
Use positivity and the mean of $f_+$.
For $C_4$ the smallest product with four coordinates in
$[1/4-3d/2,1/4+3d/2]$ of sum one occurs with two at
each end, by concavity of the logarithm on this box
section. The same density bound before integration against
$H_4$ gives $C_4/54$. For $C_m$ bound the product below by
$((1/3+v)^2-d^2)((1/6-v)^2-d^2)$ in the original coordinates,
$|v|\le d$. It is decreasing in $v$, since $t/(t^2-d^2)$
decreases for $t>d$ and $1/3+v>1/6-v$.

For $C_5$ the four offsets of the pairs through the largest
exponent from $1/2$ lie in a cube of side $2d$ with absolute
Jacobian three in the four smaller coordinates. Divide
by $4!$ and use \eqref{eq:BC}. For $C_6$ the exponents are
in $[\alpha_*,1/6+5d/3]$, of length $3d$. Retain the cube
of the first five and divide by $6!$. This proves
\eqref{eq:rational}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrr@{}}
 \toprule
 $d$ & Lower bound for $1-V(d)$ & Upper bound for $1+U(d)$\\
 \midrule
 $1/4000$ & $0.999997415$ & $1.000000037$\\
 $1/1000$ & $0.999958552$ & $1.000002334$\\
 $1/500$  & $0.999833461$ & $1.000018968$\\
 $1/400$  & $0.999738958$ & $1.000037368$\\
 $1/386$  & $0.999719496$ & $1.000041651$\\
 \bottomrule
\end{tabular}
\caption{Outward rounding in \eqref{eq:rational}.
At $1/386$ keep a fixed margin on the exponent of $Q$.}
\label{tab:bounds}
\end{table}

\subsect{Almost all moduli}
Take $0<\delta<\Delta\le1/386$ and $Q=X^{1/2+\delta}$.
Use the weights $P+M_+$ and $P-M_-$ at width $\Delta$ on
$x<n\le2x$ for $x=X/2^i$, $i\ge1$,
$x\ge X\exp(-\sqrt{\log X})$, using $P$ below these dyads.
For large $X$ we have $2Q\le x^{1/2+\Delta-(\Delta-\delta)/2}$.
The summed discrepancies are $O_{a,A,\Delta,\delta}(X(\log X)^{-A})$
for every $A$, by the two comparisons above.
Below the cutoff the elementary bound on progression counts
gives this error, including $n=a$. On each large dyad
removing nonunits from a reference count costs $O(x^{1-\alpha_*})$
before dividing by $\ph(q)$, since all prime factors exceed
$x^{\alpha_*}$ and boundedly many such primes can divide $q$.
Here $\alpha_*$ is calculated with width $\Delta$.

The masses of the two weights up to $X$, divided by $\pi(X)$,
therefore tend to $1+U(\Delta)$ and $1-V(\Delta)$.
Apply Markov's inequality, with $\ph(q)\le2Q$ and a
larger initial logarithmic saving. Outside
$O_{a,A,\Delta,\delta}(Q(\log X)^{-A})$ moduli we have
\[
       1-V(\Delta)-o(1)\le1+Z_q\le1+U(\Delta)+o(1).
\]
For any fixed strict relaxation of the bounds in
Table~\ref{tab:bounds} at $\delta<1/386$ one can first
choose $\Delta$ sufficiently close to $\delta$, by
continuity of \eqref{eq:rational}. For example, the row $1/500$
gives $0.999833<1+Z_q<1.000019$ for almost all moduli
at $Q=X^{0.502}$ in the above sense.

\section{Lifting a class through a composite divisor}\label{sec:lifts}

To retain the constant in \eqref{eq:quartic} as the exponent
decreases, we need very small divisors of the modulus. Several
small primes together may provide the divisor even if no one
of them is large enough. The dispersion argument of
\cite[Section~4]{Profiles}, related to \cite{Zhang} and
\cite[Section~17]{MayI}, used prime multipliers. We separate
the primitive conductors on the new factor. This keeps the
zero frequency diagonal even for multipliers with large
common divisors.

Here $x=MN$, $x^{0.48}\le M,N\le x^{0.52}$, $T=\min(M,N)$,
$L=\log x$ and $m\sim M$ means $M<m\le2M$. For two sequences
$\beta_m,\alpha_n$ of modulus at most one on $m\sim M,n\sim N$
write
\[
 \Delta(q,c)=\sum_{m,n}\beta_m\alpha_n
    \left(\ind_{mn\equiv c\bmod q}
                  -\frac{\ind_{(mn,q)=1}}{\ph(q)}\right).
\]
Assume the Siegel--Walfisz condition of \cite[(5.1)]{Profiles}
for at least one sequence. For $\alpha$ this means that, for
some fixed $C_1$, every $A>0$ and all $j,f\ge1$, $(b,f)=1$,
\[
 \sum_{\substack{n\sim N\\ (n,j)=1}}\alpha_n
       \left(\ind_{n\equiv b\bmod f}
              -\frac{\ind_{(n,f)=1}}{\ph(f)}\right)
     \ll_A N\tau(j)^{C_1}L^{-A}.
\]

\begin{prop}\label{prop:lifts}
Fix $A,B_0>0$. For $B$ sufficiently large,
$\sqrt x L^{-B_0}\le Q\le x^{0.51}$ and $Y\ge\max(1,Q/T)L^B$,
\begin{equation}\label{eq:lifts}
 \sum_d\max_{(b,d)=1}
  \sum_{\substack{Y<r\le x^{0.014}\\(r,d)=1,\ dr\sim Q}}
    \max_{\substack{(c,dr)=1\\c\equiv b\bmod d}}
                       |\Delta(dr,c)|\ll_{A,B_0} x L^{-A}.
\end{equation}
The implied constant may also depend on the constants
in the Siegel--Walfisz condition.
\end{prop}
In particular the class $b$ can change with $d$ but must
be common to all the lifts at that $d$.

\subsect{One base modulus}
For $(c,s)=1$ put
\[
 G_s(w;c)=\frac{1}{\ph(s)}
     \sum_{\chi\bmod s}^{*}\chi(w)\overline{\chi(c)},
\]
where the star selects primitive characters and $G_1=1$.
Fix $x^{0.46}\le d\le T$ and $(b,d)=1$. Without any
Siegel--Walfisz condition, and allowing the sequences to
depend on $d,b$, we claim that for $1\le S\le x^{0.015}$,
\begin{align}
 &\sum_{\substack{s\sim S\\(s,d)=1}}\max_{(c,s)=1}
  \abs{\sum_{\substack{m,n\\mn\equiv b\bmod d}}
                         \beta_m\alpha_n G_s(mn;c)}
   \notag\\
 &\hspace{19mm}\ll \frac xd\, L^{C_0}
       \left(S^{-1/2}+(d/N)^{1/2}+(d/M)^{1/4}\right)              \label{eq:primitive}
\end{align}
with an absolute $C_0$.

Off the units $G_s$ vanishes. On the units, M\"obius inversion gives
\[
  G_s(w;c)=\sum_{v\mid s}\mu(s/v)
           \frac{\ph(v)}{\ph(s)}\ind_{w\equiv c\bmod v}.
\]
Thus its absolute sum over one period is at most $\tau(s)$.
Choose maximizing $c_s$. For $s,t$ from the sum put $D=[s,t]$,
their least common multiple, and
\[
 J_h(n_1,n_2)=
   \sum_{\lambda\bmod D}G_s(\lambda n_1;c_s)
       \overline{G_t(\lambda n_2;c_t)}\,e_D(h\bar d\lambda).
\]
We suppress $s,t$ in $J_h$. Bars in phases denote inverses.
The Chinese remainder theorem gives $|J_h|\le\tau(s)\tau(t)$.
At zero,
\[
 J_0=\ind_{s=t}\ind_{(n_1n_2,s)=1}G_s(n_1;n_2),
\]
with value zero when $n_2$ is not a unit modulo $s$.
Indeed only units modulo $D$ occur and primitive characters
induce the same character there only if they coincide,
including their conductors.

\subsect{The first square}
Take phases $u_s$ to remove the absolute values, and
$\psi\ge0$ smooth, supported on $[1/2,5/2]$, equal to one
on $[1,2]$, with $\widehat\psi(t)\ll\exp(-c_0\sqrt{|t|})$
as in \cite[Section~4]{Profiles}. Use the Fourier transform
with phase $\exp(-2\pi i tx)$. Cauchy's inequality bounds
the square of the left hand side in \eqref{eq:primitive}
by a constant times
\[
 M\sum_m\psi(m/M)
 \abs{\sum_s u_s\sum_{mn\equiv b\bmod d}\alpha_n G_s(mn;c_s)}^2.
\]
Compare the sum over $m$ with $T_0=MN^2/d^2$.
Opening the square gives $n_2\equiv n_1\bmod d$, $(n_1,d)=1$.
Poisson summation in $m$ gives for each pair
\[
   \frac M{dD}\sum_h \widehat\psi(hM/(dD))\,
          e_d(hb\overline{D n_1}) J_h(n_1,n_2).
\]
The cost of $|h|>D\Lambda$, $\Lambda=(d/M)L^4$, is
smaller than any negative power of $x$ even after summation.
For $h=0$ we have $s=t$. Each $v\mid s$ in the formula
for $G_s$ requires $n_1\equiv n_2\bmod v$, leaving
$O(N(1+N/(dv)))$ pairs. Thus the zero frequency divided
by $T_0$ costs
\[
   \ll\sum_{s\sim S}\frac1s\sum_{v\mid s}
       \frac{\ph(v)}{\ph(s)}\left(\frac dN+\frac1v\right)
      \ll L^{O(1)}\left(\frac dN+\frac1S\right).
\]

\subsect{The second square}
Apply Cauchy's inequality to the $O(N^2/d)$ pairs $n_1,n_2$.
The nonzero contribution divided by $T_0$ is bounded by
a constant times the square root of
\begin{equation}\label{eq:secondsquare}
 \frac d{N^2}\sum_{\substack{n_1,n_2\sim N\\n_1\equiv n_2\bmod d\\(n_1,d)=1}}
 \abs{\sum_{s,t}\sum_{0<|h|\le D\Lambda}
       \frac{v_{s,t,h}}D e_d(hb\overline{D n_1})J_h(n_1,n_2)}^2,
\end{equation}
with bounded coefficients independent of $n_i$. Use primes
on the symbols of the second copy. At fixed $D,D'$ the
number of pairs with $hD'=h'D$ is at most $2\Lambda(D,D')$.
Each $D$ occurs for at most $\tau(D)^2$ pairs $s,t$ and
$|J_h|\le\tau(D)^2$. This gives a contribution to
\eqref{eq:secondsquare} of
\[
 \ll\Lambda\sum_{D,D'\le4S^2}
       \frac{\tau(D)^4\tau(D')^4}{DD'}(D,D')
              \ll L^{O(1)}d/M .
\]
For the last bound sum over common divisors $g$ with weight $g$,
use $\tau(gu)\le\tau(g)\tau(u)$ and harmonic sums of fixed
divisor powers.

Otherwise $w=hD'-h'D\ne0$, $|w|\ll S^4 L^4$.
Set $n_2=n_1+jd$, then fix $j$ and the class of $n_1$
modulo $[D,D']\le16 S^4$. Both $J$ factors are constant.
Detect the class additively, with total absolute coefficient
one. The remaining phase is $e_d(bw\overline{DD'n_1})$.
A real modulation on an interval of length at most $d$
has normalized Fourier coefficients modulo $d$ of
$\ell^1$ norm $O(\log(2d))$ by geometric summation.
Thus completion and the Weil bound \cite[Corollary~11.12]{IK}
give $x^{o(1)}(1+N/d)\sqrt{d(d,w)}$ per class.
There are $O(N/d)$ choices of $j$, so normalization leaves
$x^{o(1)}\sqrt{(d,w)/d}$ per class. The frequencies with
weight $1/D$ cost $O(\Lambda)$ per pair $s,t$.
Summing over the classes and both pairs costs at most
\[
         x^{o(1)} S^4 S^4 S^2 d^{-1/2}\le x^{-0.08+o(1)}
\]
in \eqref{eq:secondsquare}. After two square roots this is
absorbed by $S^{-1/2}$. This proves \eqref{eq:primitive}.

\begin{proof}[Proof of Proposition~\ref{prop:lifts}]
Here $x^{0.46}\le d\le2T L^{-B}$. For $(c,r)=1$,
decomposition by conductor gives
\[
  \ind_{w\equiv c\bmod r}
   =\sum_{su=r}\frac{\ph(s)}{\ph(r)}
                   \ind_{(w,u)=1}G_s(w;c).
\]
Charge the main term of $\Delta$ to $s=1$.
For $s>L^K$ fix $u,d$ and insert coprimality to $u$ in
the two sequences. Use \eqref{eq:primitive} on dyads for $s$,
with $\ph(s)/\ph(su)\le1/\ph(u)\ll L/u$. Restricting $dr$
only shortens the outer sums. The total is
$\ll xL^{O(1)}(L^{-K/2}+L^{-B/4})$, with the constant
exponent independent of $K,B$.

For $s\le L^K$, fix $s,u$ and a primitive character $\chi$
modulo $s$. Detect the class modulo $d$ by characters of
conductor $f$ with $d=fj$. Exclude only the pair $s=f=1$.
Both coefficients now carry $\chi$ and coprimality to $uj$.
For $f\sim F$ with $F>L^{K'}$ apply the multiplicative
large sieve \cite[Theorem~7.13]{IK} at fixed $j$, as in
\cite[(6.5)]{Profiles}. With weight $1/\ph(fj)\ll L/(Fj)$,
after summing on $j$ this costs
\[
       \ll L^{O(1)}(x/F+\sqrt x F+\sqrt{xM}+\sqrt{xN})
\]
before the factor $1/\ph(su)$, with $F\le2\sqrt x L^{-B}$.
For $f\le L^{K'}$ the product of $\chi$ and the primitive
character modulo $f$ is nonprincipal modulo $sf$ as $(s,d)=1$.
Apply the Siegel--Walfisz condition by classes modulo $sf$,
with auxiliary integer $uj$, and bound the other sequence
trivially. The loss is $sf\tau(uj)^{O(1)}$ for arbitrary
logarithmic saving. The sums on $u,j$ cost only powers of
$L$ by the two harmonic weights. Each of the numbers of
small $s$ and of characters at each $s$ is at most $L^K$.
Choose $K$ sufficiently large, then $K'$, then $B$, and
the Siegel--Walfisz saving last.
\end{proof}

\section{The coefficient in a shrinking range}\label{sec:mean}

We prove the two estimates at variable $\delta$ in
Theorem~\ref{th:primes}. The proof of the mean uses a different
decomposition from the one for the individual bounds.
It will only involve $N_c,W_5,N_6$. The term $W R_0$,
which has mass of order $\delta^3$, does not enter.

\subsect{Changing the sifting limit}
Write $L=\log X$, $\ell=\log L$, $V=\delta L$ and
$\theta=1/2+\delta$. Use dyads $x<n\le2x$, $x=X/2^i$,
down to $x\ge XL^{-D}$ with $D>A+20$ fixed. The remaining
part costs $O(L^{1-D})$ per modulus after normalization
by the elementary progression count. For each dyad take
\[
  \Delta=\frac{\log(Q/\sqrt x)+B_2\log\log x}{\log x}
                  =\delta(1+o(1)),\quad
     \alpha_*=0.16,\qquad \rho_*=0.57130 .
\]
This is uniform as $V/\ell\to\infty$.
In Sections~\ref{sec:triples} and \ref{sec:weights} use
$\Delta$ for the width, with these new $\alpha_*,\rho_*$.
Use $\simeq$ now for the sum on $q\sim Q$, $(q,a)=1$,
to a prescribed accuracy $x(\log x)^{-A'}$ with
$A'>A+12$, choosing $B_2$ sufficiently large afterwards.

Here are the changes in the proof. Use the varying range
of \cite[Sections~6--8, Proposition~8.1]{Profiles} for
the four regions and for lowering the two sifting limits.
The comparison of a noncentral product with $Q$ uses
the factor $(\log x)^{B_2}$ available in the definition
of $\Delta$. In the mixed region use $y_0=1-\rho_*=0.42870$.
Now $\Omega_9(y_0)-1/2>0.001$, so a fixed $\kappa>0$
suffices for the truncation in Section~\ref{sec:triples}.
The exponents within $O(\Delta)$ of $1/6$ are above
$\alpha_*$ for large $X$. Since $2\alpha_*>1/4$,
$3\alpha_*>1/3$ and $7\alpha_*>1$, all the tests of group
sizes in the last two subsections of Section~\ref{sec:triples}
and in Section~\ref{sec:weights} still hold.
In particular $P+M_+\simeq P-M_-\simeq0$ and
\begin{equation}\label{eq:rows}
                 P\simeq-6N_c+24W_5+240N_6
\end{equation}
by \eqref{eq:table} and \eqref{eq:W5}.

\subsect{Rescaling the prime densities}
For the $j$ primes in any of these counts, center the
coordinates $t_i$ at the indicated limiting exponents and
divide the differences by $\Delta$. Formula \eqref{eq:density}
in these coordinates has error $o(\Delta^{j-1})$ in mass.
Indeed on any fixed interval of a rescaled coordinate
centered at $t_0>0$, the reciprocal prime sum divided by
$\Delta$ tends to the length divided by $t_0$. This follows
by partial summation from the prime number theorem with
arbitrary logarithmic saving. For the last prime, the
exponent across its dyad varies by $O(1/\log x)=o(\Delta)$.
The prime number theorem on this dyad is uniform. Discard
arbitrarily thin strips at the boundaries in the rescaled
coordinates and apply the product convergence off them.
The argument also applies to the piecewise affine weights.
The normalized factors of the dyads are $(x/X)(1+o(1))$
and have sum $1+o(1)$.

For \eqref{eq:moving} the leading term on triples is unchanged.
In $R_0$ the condition $v+t<4/3$ of Section~\ref{sec:estimates}
is absent because the threshold is now $0.16$. Omitting
the two subtractions in \eqref{eq:volumes} gives $5/9$
and $87/1024$. Hence the coefficient is
\[
                 256+648(16\cdot5/9+8\cdot87/1024)/3=37165/16 .
\]
The two comparisons and Markov's inequality, as at the
end of Section~\ref{sec:estimates}, now prove \eqref{eq:moving}.
All discrepancies outside the exceptional set can be made
$O(L^{-5})$ after normalization by increasing $A'$.

\subsect{A signed estimate}
For any row $G$ of \eqref{eq:rows}, including a fixed
subdivision by linear comparisons on the prime exponents,
we have
\begin{equation}\label{eq:signed}
        \sum_{\substack{q\sim Q\\(q,a)=1}}D_q(G;(x,2x])
                              \ll_{a,A'} x(\log x)^{-A'}.
\end{equation}
We explain the range as in \cite[Section~4]{Transfers}.
Separate by the boxes of Section~\ref{sec:triples}, now
for primes. Take the smallest prime, of scale $N$ between
$x^{0.16}$ and $O(x^{1/4})$, and combine the others into a
bounded coefficient of scale $M\asymp x/N$. Apply Drappeau
\cite[Theorem~5.1, pp.~23--24 of the preprint]{Drap}
with $a_1=a$, $a_2=1$. For his sufficiently small fixed
$\eta_0>0$ we have
\[
  (MN)^{\eta_0}\le N\le Q^{2/3-\eta_0},\qquad (MN)^{1/4}\le Q .
\]
For the upper margin $\eta'>0$ given for this $\eta_0$,
we have $Q\le(MN)^{1/2+\eta'}$ eventually since $\delta=o(1)$.
A conductor cutoff $R'=(\log x)^{D'}$, with $D'$ sufficiently
large after the box subdivision, meets the required power
bound, as does $|a|$.

The signed estimate, with the principal character replaced
by the projection onto characters of conductor at most $R'$,
is $O(x(\log x)^{O(1)}/R')$ per box. To keep only the
principal character, use the Siegel--Walfisz theorem
\cite[Chapter~5]{IK} for the inducing primitive character
on the prime interval. Primes removed by induction divide
$q$, so there are boundedly many at this scale. For each
$q$ there are $O((R')^2)$ characters to consider. Take the
logarithmic saving sufficiently large after $D'$ is fixed,
bound the other factor trivially and sum with $1/\ph(q)$.
This proves \eqref{eq:signed}.

\subsect{The closest partition}
Follow \cite[Section~14]{Profiles}. For a list of prime
exponents write
\[
  \sigma(\mathbf t)=\min_{\varnothing\ne S\subsetneq\{1,\ldots,j\}}
           \abs{\sum_{i\in S}t_i-\tfrac12}.
\]
It is at most $\Delta$ in each row. Fix $0<\eta<1/10$ and
$0.08<b<0.1$. Divide $[0,1]$ into intervals of length
at most $\eta$ for $\sigma/\Delta$. Choose one attaining
subset with a fixed rule for ties. For a piece with
upper endpoint $u$ put $c=(1+u+\eta)\delta$.
We claim negligible discrepancy in sum of absolute values
on moduli having a divisor
\begin{equation}\label{eq:divisor}
                         X^c<r\le X^b .
\end{equation}
Constants may now depend on $\eta,b$.

The tests defining each piece use a fixed number of
linear comparisons. Separate into boxes and group by the
attaining subset, giving two scales $M,N$ with $MN\asymp x$,
$\min(M,N)\gg\sqrt x\,x^{-u\Delta}$. Both grouped coefficients
are bounded, with all prime factors above $x^{0.16}$.
For the Siegel--Walfisz conditions fix all but one prime.
For small progression moduli apply Siegel--Walfisz on
its interval after inverting the other factors. The extra
coprimality condition with an integer $j'$ removes at
most $\tau(j')$ primes per fixed tuple and costs a power
saving up to that divisor factor. For moduli above a
sufficient power of the logarithm use bounded multiplicities
and the elementary progression count. These checks are
the ones in \cite[Sections~6 and~14]{Profiles}.

If $r>X^{0.012}$ with $r\sim Q_1$, $q/r\sim Q_2$ then
$Q_1^{12}Q_2^7\ll X^{7\theta+5b}$ and
$\log_X Q_2\le\theta-0.012+o(1)$.
Thus $Q_1^{12}Q_2^7<x^{4-19\xi}$ and
$x^\xi Q_2<N<x^{1-6\xi}/Q_2$ for some fixed $\xi>0$.
Apply \cite[Proposition~8.2]{MayI} on these dyads.

For $r\le X^{0.012}$ with $(r,q/r)=1$ use
Proposition~\ref{prop:lifts} at scale $MN$. In fact
\[
        cL-\log(Q/\min(M,N))\ge \eta V-O(\ell),
\]
which leaves any required logarithmic margin. The upper
cutoff fits inside $(MN)^{0.014}$. Both estimates allow
the summation over boxes by increasing the initial saving.
Multiple counting only enlarges these upper bounds.

We justify the coprimality proviso. Moduli divisible by
$p^j>X^{0.006}$ with $j\ge2$ have reciprocal totient mass
$O(X^{-0.003+o(1)})$ by summing on prime powers, using the
first power exceeding the threshold for each $p\le X^{0.003}$.
The trivial estimate $O(x/\ph(q))$ for a row suffices there.
On the other moduli, if a prime in \eqref{eq:divisor} occurs,
take its full power in $q$, still in range. Otherwise multiply
successive full powers at primes $\le X^c$ up to the first
crossing of $X^c$. If \eqref{eq:divisor} is possible, there
is a crossing and the result is at most
$X^{c+0.006}<X^{0.012}$ for large $X$. It is coprime to its
complement. This proves the claim.

\subsect{The missed divisors}
Since $2c<b$, absence of \eqref{eq:divisor} is equivalent
to $q=dn$ with $d\le X^c$ and $P^-(n)>X^b$. Indeed the
first product of primes $\le X^c$ crossing $X^c$ would
be at most $X^{2c}$. For $n\sim Q/d$ under this restriction,
$1/\ph(n)=(1+o(1))/n$ and $(n,a)=1$. Uniformly for these $d$,
\[
        \sum_{\substack{n\sim Q/d\\ P^-(n)>X^b}}\frac1n
       =\frac{\log2}{b L}
           \left(\omega(1/(2b))+o_b(1)\right).
\]
To see this as in \cite[Section~14]{Profiles}, group by the
bounded number of primes in $n$ and apply the prime density
calculation \eqref{eq:density} in units of $bL$, omitting
squares at cost $O(X^{-b})$. The resulting density is
$\sum_{j\ge1}f^{*j}/j!$ for $f(t)=\ind_{t\ge1}/t$ extended
by zero below one, with ordinary continuous convolution.
Multiplying by $t$ gives $t\omega(t)=1$ on $[1,2]$ and
$(t\omega(t))'=\omega(t-1)$ for $t>2$. The argument
$\log(Q/d)/(bL)$ tends uniformly to $1/(2b)>1$, where
the density is continuous.

Finally
$\sum_{d\le T,(d,a)=1}1/\ph(d)=C_a\log T+C_a'+o(1)$,
$C_a>0$, by expanding $d/\ph(d)=\sum_{j\mid d}\mu^2(j)/\ph(j)$
and using harmonic summation. The normalizing mass tends
to $C_a\log2$ and $cL\to\infty$. The probability of
missing the divisor is therefore
\begin{equation}\label{eq:probability}
                         c\,\omega(1/(2b))/b+o_b(c).
\end{equation}

\subsect{The leading cube}
For a nonnegative piece of mass $m$ the negative part of
its discrepancy is at most $m/\ph(q)$. Bound that part
using the estimate for \eqref{eq:divisor} if available,
and the mass bound otherwise. Apply $|z|=2(-z)_++z$ and
\eqref{eq:signed} on \emph{all} moduli of the dyad coprime
to $a$, without any divisor restriction.

The probability normalization converts the expected absolute
prime error to the sum of absolute discrepancies divided by
$\pi(X)$ and the normalizing mass, with a negligible cost
for the initial segment. Use \eqref{eq:rows} and the triangle
inequality. In \eqref{eq:probability} the factor $O_b(\delta)$
makes the last two rows negligible since their masses relative
to the primes are $O(\delta^4)$ and $O(\delta^5)$.
On $N_c$ the three scaled pair offsets have limiting uniform
distribution on $[-1,1]^3$, with the other pairs complementary
up to $o(1)$. The limiting mean of $\sigma/\Delta$ is the
mean of the minimum of the three absolute coordinates, namely
$\int_0^1(1-t)^3\dd t=1/4$. The use of $u$ costs at most
$\eta$ on this mean. Since $6N_c$ has relative mass
$(256+o(1))\delta^3$, summing the dyads gives
\[
   \limsup_{X\to\infty}\frac{\E |Z_q|}{\delta^4}
       \le 512\,\frac{\omega(1/(2b))}{b}
                            (1+1/4+2\eta).
\]
Take $\eta\downarrow0$ and $b\uparrow1/10$ to prove
\eqref{eq:quartic}.

To enclose the coefficient, start with $W(t)=t\omega(t)=1$
on $[1,2]$ and integrate $W(t-1)/(t-1)$ up to five in steps of
$10^{-5}$. On each step use opposite endpoint bounds
for $W$ and the reciprocal denominator, since $W$ is
nondecreasing. Round increments outwards in units of
$10^{-14}$. This gives
$3593.297814640\le6400\omega(5)\le3593.319379286$.

\subsect{Acknowledgement}
I thank Runbo Li for suggesting the question about products
of primes beyond the square root in a fixed class with
unrestricted moduli that motivated
Section~\ref{sec:triples}.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches, code
and internal reviews. The script \texttt{trace\_checks.py}
compares finite traces with the projection formulas,
tests the local conductor identities and checks the numerical bounds. The supplement
\texttt{FreeMoments.lean} checks selected algebraic identities
and inequalities. The geometric and analytic arguments are
outside these checks. The proofs are proposed arguments.
No part is claimed to have been verified and understood by
a human.

\end{document}